\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{array,booktabs,longtable,graphicx}
\usepackage[margin=28mm,headheight=15pt,headsep=14pt,footskip=26pt]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{paperblue}{RGB}{18,67,98}
\usepackage[unicode,colorlinks=true,linkcolor=paperblue,urlcolor=paperblue,citecolor=paperblue,bookmarksnumbered=true,pdfauthor={Li Haoye}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\author{Li Haoye}
\date{}
\theoremstyle{plain}
\newtheorem{principal}{Theorem}

\hypersetup{pdftitle={The classification of finite simple Hurwitz groups}}
\title[Finite simple Hurwitz groups]{The classification of finite simple Hurwitz groups}
\subjclass[2020]{Primary 20D06. Secondary 20F05, 20G40, 30F10}
\keywords{Hurwitz group, triangle group, finite simple group, central extension,
Riemann surface}
\begin{document}
\begin{abstract}
We give explicit criteria for a finite simple group to be generated
by an involution and an element of order three whose product has
order seven. The criteria use only the name of the group, its
dimension or rank, and arithmetic in the field parameters. We assemble
the family theorems of a series of companion manuscripts with earlier
classifications and prove sharp uniform dimension bounds for the six
classical families. We also determine the obstruction to lifting a
given pair through an arbitrary central quotient. For fixed type,
rank and characteristic, the extension degrees giving Hurwitz groups
form an effectively ultimately periodic set.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\section{The problem and the results}\label{sec:intro}

There are two simple groups of order
\(5^9(5^2-1)(5^4-1)(5^6-1)/2\) that illustrate the question of
this paper. The group \(\mathrm{PSp}_6(5)\) occurs as the group of
holomorphic automorphisms of a compact Riemann surface attaining
Hurwitz's bound. The group \(\mathrm{P}\Omega_7(5)\) does not. The
order fixes the genus that would be required of such a surface.
What distinguishes the groups is the way in which elements of
orders two and three can act together.

\subsection{Surfaces and pairs}
Write
\[
 \Delta=\langle a,b\mid a^2=b^3=(ab)^7=1\rangle .
\]
For a finite group \(G\) let \(\mathcal H(G)\) mean that there are \(x,y\in G\)
with
\begin{equation}\label{eq:pair}
 G=\langle x,y\rangle,\qquad (|x|,|y|,|xy|)=(2,3,7).
\end{equation}
In a quotient of \(\Delta\), if one of \(a,b,ab\) becomes trivial,
the orders of the remaining images divide two coprime integers, so the
whole quotient is trivial. Thus \(\mathcal H(G)\) holds precisely for
the nontrivial finite quotients of \(\Delta\). In particular it passes
to nontrivial quotients. In the abelianization the order of \(ab\)
divides both six and seven. Hence \(\Delta\) is perfect, ruling out
the cyclic simple groups.

To recall the geometric meaning of this condition, suppose that \(G\)
acts faithfully by holomorphic automorphisms on a compact Riemann
surface of genus \(g\ge 2\). If the quotient has genus \(h\) and the
ramification indices are \(e_1,\ldots,e_s\), Riemann--Hurwitz gives
\[
 0<\frac{2g-2}{|G|}=2h-2+\sum_{i=1}^s(1-e_i^{-1}).
\]
The smallest positive value on the right is \(1/42\). Indeed, the
positive values for \(h\ge 1\) are at least \(1/2\), and for \(h=0\)
and \(s\ge4\) at least \(1/6\). This leaves \(h=0,s=3\).
Order the indices increasingly. If \(e_1\ge3\), the expression is
at least \(1/12\). If \(e_1=2\) and \(e_2\ge4\), it is at least \(1/20\).
For \(e_1=2,e_2=3\) the least admissible third index is seven.

Equality in \(|G|\le84(g-1)\) therefore gives three branch cycles
\(x,y,(xy)^{-1}\) satisfying \eqref{eq:pair}. Conversely, use the
regular action of \(G\) and this triple as monodromy data. The Riemann
existence theorem gives a connected regular branched cover. Its genus
is \(1+|G|/84\), so the deck group already attains the bound and is
the full holomorphic automorphism group. Such a group is called a
\emph{Hurwitz group}. For background see \cite{Con10,JZ20}.

\subsection{Classification}
\begin{principal}\label{thm:main}
A finite simple group is a Hurwitz group if and only if it is
nonabelian and satisfies the corresponding criterion of
Section~\ref{sec:tables}. The criteria give the same answer under
every identification of two names for a simple group. They require
only integer arithmetic and finite tables.
\end{principal}

In stating a uniform bound we use the dimension of the natural module.
The minimum is taken among admissible dimensions, subject to the
parity restriction in each row.

\begin{principal}\label{thm:bounds}
In each of the following six families, \(N\) is the least admissible
dimension such that \(\mathcal H\) holds for every admissible dimension
\(n\ge N\) and every indicated field. The last column gives a
counterexample in the preceding admissible dimension.
\end{principal}

\begin{center}
\begin{tabular}{@{}llcl@{}}
\toprule
Simple group & Fields & \(N\) & Counterexample\\
\midrule
\(\mathrm{PSL}_n(q)\)& all &32& \(\mathrm{PSL}_{31}(3)\)\\
\(\mathrm{PSU}_n(q)\)& all &39& \(\mathrm{PSU}_{38}(4)\)\\
\(\mathrm{PSp}_n(q)\)& all &26& \(\mathrm{PSp}_{24}(2)\)\\
\(\mathrm P\Omega_n(q)\), \(n\) odd & odd &25& \(\mathrm P\Omega_{23}(3)\)\\
\(\mathrm P\Omega_n^+(q)\), \(n\) even & all &26& \(\mathrm P\Omega_{24}^+(2)\)\\
\(\mathrm P\Omega_n^-(q)\), \(n\) even & all &26& \(\mathrm P\Omega_{24}^-(2)\)\\
\bottomrule
\end{tabular}
\end{center}
For example, the symplectic bound corresponds to rank \(13\).
If odd-dimensional orthogonal notation is used also in characteristic
two, the bound in the fourth row becomes \(27\) (Section~\ref{sec:lifts}).

\begin{principal}\label{thm:exceptional}
Let \(q=p^f\) with \(p\) prime and \(f\ge1\). For the simple groups of
the following five types the criteria are as follows.
\begin{enumerate}
\item \(F_4(q)\) is Hurwitz if and only if \(p\ne2\) or \(3\mid f\).
\item Each of \(E_6(q)\) and \({}^2E_6(q)\) is Hurwitz if and only if
\(q\ne2\) and \(p\ne7\).
\item \(E_7(q)\) and \(E_8(q)\) are Hurwitz for every \(q\).
\end{enumerate}
\end{principal}

\subsection{Structure of the proof}
The large-rank results of Lucchini, Tamburini and Wilson
\cite{LT,LTW} and the intermediate-rank constructions of Vsemirnov
\cite{V04} are starting points for the classical groups. Restrictions
on the possible classes have a complementary role. Among the sources
we use are Vincent and Zalesski \cite{VZ} and Pierro \cite{Pi1,Pi2}.
Two places where the conclusions require particular care are the
unitary groups of dimensions 19 and 23 in characteristic two
\cite{P3} and the twisted group \({}^2E_6(2)\) \cite{P7}.
We give the precise points of disagreement in Sections~\ref{sec:classical}
and~\ref{sec:exceptional}.

The essential difficulty for a positive result is to satisfy
\emph{all} generation tests with a single pair. A proper image may
stabilize a subspace, descend to a proper subfield, or lie in a
subgroup of a different type. In a construction one must find a point
over the given field outside the union of the bad loci. In a counting
proof the full solution set and each contribution from proper images
must be measured in the same units. For a negative result one must
also allow all central lifts. Even a complete exclusion of strict
pairs in a covering group may leave pairs in its simple quotient.

This paper is the synthesis of a series. It uses the family theorems of
the companion manuscripts identified at the end of the paper. In
particular, the assertion for all simple groups depends on those
proofs. We give the criteria first, explain the lift obstruction and
the low-rank identifications, and establish the inputs from earlier
classifications in Section~\ref{sec:prior}. Sections~\ref{sec:classical}
and~\ref{sec:exceptional} assemble the family theorems, checking the
parameters at the boundaries. The six lower bounds in
Theorem~\ref{thm:bounds} are proved here. We then determine the form of
the answer along an extension tower. Appendix~\ref{sec:certificates}
gives five tools for checking generation certificates, including a
worked example over \(\mathbb F_{13}\). For a separate optimization
problem about words, see \cite{P11}.

\section{The complete criteria}\label{sec:tables}
Except for the explicit exclusions and the two tables of exceptions in
Section~\ref{sec:linear}, the conditions below specify when the answer
is \emph{yes}. Every condition is necessary and sufficient for the
indicated parameters. All disjunctions are inclusive. The small
isomorphisms are dealt with in Section~\ref{sec:lifts}.

\subsection{Alternating and sporadic groups}
For \(n\ge5\), the answer for \(A_n\) is yes except in the following
62 degrees. Intervals include their endpoints.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Range & Degrees excluded\\
\midrule
5--34&5--14, 16--20, 23--27, 30--34\\
35--69&38--41, 44, 46--48, 53--55, 59--62, 67--69\\
70--104&74--76, 82, 83, 89, 90, 95, 97, 103, 104\\
105--167&110, 111, 118, 125, 131, 139, 146, 167\\
\bottomrule
\end{tabular}
\end{center}
Exactly twelve sporadic simple groups are Hurwitz:
\[
 J_1,\ J_2,\ J_4,\ \mathrm{Co}_3,\ \mathrm{Fi}_{22},\
 \mathrm{Fi}'_{24},\ \mathrm{He},\ \mathrm{Ru},\
 \mathrm{HN},\ \mathrm{Ly},\ \mathrm{Th},\ \mathbb M.
\]
Here \(\mathbb M\) is the Monster and \(\mathrm{Fi}'_{24}\) denotes
the simple derived group. The Tits group appears in
Section~\ref{sec:extable}.

\subsection{Fields, dimensions and the first linear and unitary groups}
Throughout the tables \(q=p^f\), with \(p\) prime and \(f\ge1\). In
the unitary case \(q\) is the order of the fixed field, so the matrix
field has order \(q^2\). Put
\[
 r=q\bmod 7,\qquad S=\{q:q\equiv\pm1\pmod7\}.
\]
In a condition, \(S\) alone stands for \(q\in S\). An even or odd field
means that \(q\) is even or odd, respectively. Let \(o_m(b)\) denote
the multiplicative order of \(b\) modulo \(m\) when \((m,b)=1\).

The subscripts are natural dimensions. For
\(\mathrm{PSL},\mathrm{PSU},\mathrm{PSp},\mathrm P\Omega_{\rm odd},
\mathrm P\Omega_{\rm even}^{+},\mathrm P\Omega_{\rm even}^{-}\)
we start in dimensions \(2,3,4,7,8,8\), respectively. Only nonabelian
simple groups enter the tables. Thus we omit
\(\mathrm{PSL}_2(2),\mathrm{PSL}_2(3),\mathrm{PSU}_3(2)\)
and \(\mathrm{PSp}_4(2)\). When a derived group is simple, apply
the criterion for that simple group.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
\(n\)&\(\mathrm{PSL}_n(q)\)&\(\mathrm{PSU}_n(q)\)\\
\midrule
2&\(f=1\) if \(p\bmod7\in\{0,1,6\}\), \(f=3\) otherwise&as for \(\mathrm{PSL}_2\)\\
3&\(q=2\)&none\\
4&none&none\\
5, 6, 7 (generic)&\(m\) odd and \(f=m\)&\(m\) even and \(2f=m\)\\
\bottomrule
\end{tabular}
\end{center}

Before using the last row, separate \(n=5\) with \(p=5,7\), \(n=6\)
with \(p=3\), and \(n=7\) with \(p=7\). Among \emph{all} these
special cases the only positive answer is \(\mathrm{PSU}_5(49)\),
with matrix field of order \(49^2\). Otherwise take \(m=m_n\) where
\[
 m_5=o_5(p)o_7(p^2),\qquad m_6=o_9(p),\qquad m_7=o_{49}(p).
\]
For instance \(o_9(2)=6\), giving \(\mathrm{PSU}_6(8)\) as the only positive unitary case of degree six in characteristic two. No \(\mathrm{PSL}_6(2^f)\) is Hurwitz.

\subsection{The remaining projective special linear groups}\label{sec:linear}
\begin{center}
\begin{tabular}{@{}rl@{}}
\toprule
\(n\)&Condition for \(\mathrm{PSL}_n(q)\)\\
\midrule
8& \(q\equiv1\pmod4\)\\
9& \(q\equiv1\pmod3\) and the rule for dimension nine below\\
10& \(q\equiv1\pmod5\) and \(r\notin\{3,5\}\)\\
11& \(q\equiv1\pmod{11}\) and \(r\notin\{3,5\}\)\\
12& use the rule for dimension twelve below\\
13& \(q\equiv1\pmod{13}\)\\
14& \(q\equiv1\pmod3\) or \(q\equiv1\pmod{49}\)\\
15--31& all, subject to the two tables of exceptions below\\
\(\ge32\)& all\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Dimension nine.}
Assume \(q\equiv1\pmod3\). Accept \(r\in\{0,1,6\}\) and reject
\(r\in\{3,5\}\). For \(r\in\{2,4\}\), accept precisely when
\begin{enumerate}
\item \(f=1\), or
\item \(f=2\) and
\((p\bmod3,p\bmod7)\in\{(1,3),(1,5),(2,2),(2,4)\}\).
\end{enumerate}

\paragraph{Dimension twelve.}
For even \(q\) the criterion is \(3\mid f\).
For odd \(q\) stop at the first applicable step.
\begin{enumerate}
\item If \(r=1\), accept.
\item If \(r\in\{0,6\}\) or \(f=1\), accept precisely if \(q\equiv1\pmod8\)
or \(q\equiv1\pmod9\).
\item Otherwise require \(f=2\).
If \(p\bmod7\in\{2,4\}\), also require \(p\bmod8\in\{3,5,7\}\)
or \(p\bmod9=8\). In the other cases require \(p\bmod8\in\{1,3,5\}\)
or \(p\bmod9=1\).
\end{enumerate}

\paragraph{Dimensions fifteen to thirty-one.}
Always use the actual centre order \(z=\gcd(n,q-1)\). In characteristics
two and three use \(D_j\) and \(B_j\), respectively, where
\(j=\min(f\bmod6,(-f)\bmod6)\) with least nonnegative residues.
Use \(C_7\) in characteristic seven. In the remaining characteristics
choose \(A_i\) as follows.
\begin{center}
\begin{tabular}{@{}lcccccccc@{}}
\toprule
\(q\bmod21\)&1&20&2,11&10,19&4,16&5,17&8&13\\
\(i\)&1&2&3&4&5&6&7&8\\
\bottomrule
\end{tabular}
\end{center}

First reject every listed combination of dimension, field symbol
and centre order in the following table. A blank excludes nothing.
\begin{center}\small
\begin{tabular}{@{}rlll@{}}
\toprule
\(n\)&\(z=1\)&\(z=2\)&\(z=3\)\\
\midrule
15&\(A_2,A_3,A_6,B_1,B_2,B_3,D_1\)&&\(D_2\)\\
16&\(D_1,D_2\)&\(A_2,A_3,A_6,B_1,B_3\)&\\
17&\(A_2,A_4,A_6,A_8,B_1,B_3,C_7,D_1,D_2\)&&\\
18&&\(A_6,B_1,B_3\)&\\
19&\(A_2,A_3,A_6,B_1,B_2,B_3,D_1,D_2\)&&\\
20, 22&\(D_1\)&&\\
23&\(A_3,A_4,A_5,A_6,B_1,B_2,D_1,D_2\)&&\\
24&&\(A_6,B_1\)&\\
25&\(A_6,B_1,B_2\)&&\\
31&\(A_6,B_1\)&&\\
\bottomrule
\end{tabular}
\end{center}

The next table imposes an additional test. Accept a listed combination
exactly when its last column holds. Accept all parameters appearing
in neither table.
\begin{center}\small
\begin{tabular}{@{}rlrl@{}}
\toprule
\(n\)&Symbol&\(z\)&Additional test\\
\midrule
15&\(A_4,A_5,A_8\)&3&\(f=1\) or \(q\equiv1\pmod9\)\\
15&\(C_7\)&3&\(f=1\) or \(3\mid f\)\\
16&\(A_4,A_5\)&2&\(f=1\)\\
17&\(A_4,A_6\)&17&\(f=1\)\\
18&\(A_2\)&2&\(f=1,\ p\bmod84=41\), or \(f=3,\ p\bmod84\in\{5,17\}\)\\
\bottomrule
\end{tabular}
\end{center}
The tables contain 52 and 9 classes, respectively.
In dimension 17 the field orders \(19,103,103^7\) are all \(19\)
modulo 21, hence have symbol \(A_4\). The respective centre orders
are \(1,17,17\). The first case is excluded. The other two require a
prime field, so the answers in order are no, yes and no.

For another example take \(n=15\), \(p=7\). Since \(7\equiv1\pmod3\)
and \(o_5(7)=4\), if \(4\mid f\) the centre has order \(15\) and neither
table applies. Otherwise \(z=3\), and one needs \(f=1\) or \(3\mid f\).
Using the symbol \(C_7\) alone would miss the first case.

\subsection{The remaining projective special unitary groups}\label{sec:unitary}
Write \(d_j\) for \(j\mid(q+1)\) and \(a=q\bmod21\). From dimension
eight onwards every dimension omitted from this table has answer yes.
The middle column refers to the exponent \(f\) in \(q=2^f\).

\begin{center}\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}r p{39mm} p{81mm}@{}}
\toprule
\(n\)&Even \(q\)&Odd \(q\)\\
\midrule
8&none&\(d_4\)\\
9&\(f\equiv3\bmod6\)&\(d_3\) and \((S\text{ or }(f=1,\ r\in\{3,5\}))\)\\
10&\(f\equiv6\bmod12\)&\(d_5\) and \(r\notin\{2,4\}\)\\
11&\(f\equiv15\bmod30\)&\(d_{11}\) and \(r\notin\{2,4\}\)\\
12&\(f\equiv3\bmod6\)&\(r=6\), or \((p=7,\ f\text{ odd})\), or
\((d_8\text{ or }d_9)\) together with
\((r=1\text{ or }(f=1,\ r\in\{2,3,4,5\}))\)\\
13&\(f\equiv6\bmod12\)&\(d_{13}\)\\
14&\(f\) odd&\(d_3\) or \(d_{49}\)\\
15&\(f=1\), \(f\equiv3\bmod6\) or \(f\equiv2\bmod4\)&\(r=6\), or
\((f=1,\ d_3)\), or \(d_5\), or \(d_9\)\\
16&none&\(r=6\), or \(q\bmod42=29\), or \(d_4\), or \((f=1,\ d_3)\)\\
17&\(f=4\) or \(f\equiv12\bmod24\)&see below\\
18&\(f\) odd&see below\\
19&\(f\equiv3\bmod6\)&at least one of \(d_3,d_7,d_{19}\)\\
20&\(4\nmid f\)&all\\
22&\(f\) odd&all\\
23&\(f\equiv3\bmod6\)&\(d_{23}\) or \(r\in\{0,1,6\}\)\\
24&\(3\mid f\)&\(d_4\) or \(a\notin\{4,9,16,18\}\)\\
25&\(3\mid f\) or \(f\equiv2\bmod4\)&\(d_5\) or \(a\notin\{3,4,9,12,16,18\}\)\\
26, 32, 38&\(f\) odd or \(3\mid f\)&all\\
30&\(f\bmod12\notin\{4,8\}\)&all\\
31&\(3\mid f\)&\(d_{31}\) or \(d_3\) or \(r\notin\{2,4\}\)\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Dimension seventeen, odd \(q\).}
If \(d_{17}\) fails, require
\[
 q\bmod42\in\{3,5,13,17,19,27,31,33,41\}.
\]
If \(d_{17}\) holds, require \(r\notin\{2,4\}\) or \(2f=o_{17}(p)\).

\paragraph{Dimension eighteen, odd \(q\).}
In characteristic three require \(f\) odd. In characteristic seven
require \(f=1\). For \(p\notin\{3,7\}\), accept the union of
\begin{enumerate}
\item \(a\in\{2,5,8,10,11,13,17,19,20\}\),
\item \(f=1\) and \(p\bmod84=43\),
\item \(f=3\) and \(p\bmod84\in\{67,79\}\).
\end{enumerate}

For example, the even column admits \(q=8\) in dimensions \(19\) and
\(23\), but excludes \(q=64\) in both. Under this quadratic extension
of the fixed field, the new involution \(b\mapsto b^{64}\) acts
trivially on the old matrix field \(\mathbb F_{64}\), whereas the old
involution acts as \(b\mapsto b^8\). Moreover, merely extending scalars
on matrices in a general linear group cannot enlarge the group
generated by those matrices.

\subsection{Symplectic and orthogonal groups}\label{sec:forms}
Write \(B\) for the odd-dimensional orthogonal family and \(D^+,D^-\)
for the two types in even dimension. In the symplectic family only even
dimensions occur. Starting with the minima in Section~2.2, accept all
dimensions not mentioned in the relevant column. The last row adds
one condition specific to the minus type.

\begin{center}\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}l p{47mm} p{78mm}@{}}
\toprule
Family & Even \(q\) & Odd \(q\)\\
\midrule
\(\mathrm{PSp}\)&
Exclude \(4,6,8,10,12,16\). For \(18,24\) require \(3\mid f\).&
Exclude \(4\). For \(6\) require \(q\ge5\).
For \(8\) require \(p\ne7\). For \(10\) require \(S\) and \(p\ne3\).
For \(12\) require \(S\). For \(16\) require \(p\ne3\).
For \(18\) require \(r\in\{0,1,6\}\).\\[3pt]
\(B\)&
Use \(\mathrm{PSp}_{n-1}(q)\).&
Exclude \(7\). For \(9\) require \(S\). For \(11\) require \(S\)
and \(p\ne3\). For \(13\) require \(p\ne7\). For \(17\) require
\(r\in\{0,1,6\}\) and \(p\ne3\). For \(23\) require \(p\ne3\) or
\(3\mid f\).\\[3pt]
\(D^\pm\)&
Exclude \(10\). For \(8,14\) require \(f\ge2\). For \(12,16,18,24\)
require \(3\mid f\).&
Exclude \(10\). For \(8,14\) require \(p\ne3\). For \(16,18\)
require \(S\). For \(24\) require \(r\in\{0,1,6\}\).\\[3pt]
\(D^-\)& No further restriction.&
For \(12\) require \(r\in\{0,1,6\}\).\\
\bottomrule
\end{tabular}
\end{center}

Thus in dimension twelve over an odd field the plus type always
qualifies, and the two answers differ precisely for \(r\in\{2,3,4,5\}\).
In dimensions eight and fourteen the odd-field answer for either
orthogonal type is independent of \(q\bmod7\).

\subsection{Exceptional simple groups}\label{sec:extable}
For a twisted group use the parameter \(q\) in its name. For the
Suzuki and Ree groups the odd exponents are indicated explicitly.
The small derived groups are considered separately.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Group&Condition\\
\midrule
\(G_2(q)\), \(q\ge3\)&\(q\ge5\)\\
\({}^2B_2(2^{2m+1})\), \(m\ge1\)&none\\
\({}^2G_2(3^{2m+1})\), \(m\ge1\)&all\\
\({}^3D_4(q)\)&\(p\ne3\) and \(q\ne4\)\\
\({}^2F_4(2^{2m+1})\), \(m\ge1\)&\(m\equiv1\pmod3\)\\
\({}^2F_4(2)'\) (Tits group)&none\\
\(F_4(q)\)&\(p\ne2\) or \(3\mid f\)\\
\(E_6(q)\), \({}^2E_6(q)\)&\(q\ne2\) and \(p\ne7\)\\
\(E_7(q)\), \(E_8(q)\)&all\\
\bottomrule
\end{tabular}
\end{center}

For example, \({}^2F_4(8)\) corresponds to \(m=1\) and qualifies.
The same row does not cover the Tits group. The two forms of \(E_6\)
have identical tests, although in characteristic seven only the split
form requires an analysis of a nontrivial central kernel.

\section{Central lifts and changes of name}\label{sec:lifts}

Passing to a central quotient can change the three orders of a pair.
Reinterpreting the same simple group in a different family cannot.
We first isolate exactly what can be lost in a quotient.

\subsection{The obstruction for a given pair}
Let \(Z\leq Z(H)\) for a finite group \(H\), and fix a generating pair
\(x,y\) of type \((2,3,7)\) in \(G=H/Z\). A \emph{strict lift} is a
pair of representatives of the same type in \(H\). A strict generating
pair in \(H\) is required to generate \(H\), but when asking for its
existence we need not specify its image in \(G\).

\begin{proposition}\label{prop:lift}
Take any lifts \(X,Y\) and put \(U=X^2,\ V=Y^3,\ W=(XY)^7\).
Then
\[
 u=U^{21}V^{14}W^{-6}\in Z
\]
depends only on the ordered pair \(x,y\). It has a unique pair of
representatives \(X_0,Y_0\) satisfying
\[
 X_0^2=Y_0^{-3}=(X_0Y_0)^7=u.
\]
A strict lift exists precisely when \(u=1\). If \(H\) is perfect,
every pair of lifts generates \(H\).
\end{proposition}

\begin{proof}
Replacing \(X,Y\) by \(aX,bY\), with \(a,b\in Z\), multiplies
\(U,V,W\) by \(a^2,b^3,(ab)^7\). In the expression for \(u\)
each of \(a,b\) has exponent \(42-42=0\). Take
\[
 a=U^{10}V^7W^{-3},\qquad b=U^{-7}V^{-5}W^2 .
\]
Then \(a^2U=u,\ b^3V=u^{-1}\) and \((ab)^7W=u\). This construction
uses no extraction of roots in \(Z\).

If the common value for a pair of representatives is \(v\), then
\(u=v^{21-14-6}=v\). Comparing any two such pairs now gives
\(c,d\in Z\) with \(c^2=d^3=(cd)^7=1\). The corresponding map
\(\Delta\to Z\) is trivial by perfection. For \(u=1\) the orders
are exact since the images already have those orders. Conversely a
strict lift has common value one. Finally, if \(K=\langle X,Y\rangle\),
then \(H=KZ\), so \(H'=[K,K]\le K\). This proves the last assertion.
\end{proof}

Some constructions use the inverse obstruction
\(\omega=W^6 U^{-21} V^{-14}=u^{-1}\). Others prescribe two of
the three powers first. The following conversions use the actual
central kernel, which can vary even with fixed dimension and
characteristic.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Conditions on the representatives & Sufficient hypothesis & Value of \(u\)\\
\midrule
\(X^2=Y^{-3}=(XY)^7\) & none & common value\\
\((XY)^7=1,\ X^2=Y^{-3}=\alpha\) & \(7\nmid |Z|\) & \(\alpha^7\)\\
\(X^2=(XY)^7=1,\ Y^3=\beta\) & \(\gcd(14,|Z|)=1\) & \(\beta^{14}\)\\
\(Y^3=(XY)^7=1,\ X^2=\gamma\) & \(\gcd(21,|Z|)=1\) & \(\gamma^{21}\)\\
\bottomrule
\end{tabular}
\end{center}

\begin{corollary}\label{cor:lift}
Under the stated hypothesis each row specifies a unique pair of
representatives, and the conversion in the last column is invertible.
\end{corollary}
\begin{proof}
For the last three rows there is a unique lift of \(xy\) of order seven,
since the seventh power map on \(Z\) is bijective. Once the product
has been fixed the remaining choices have the form \(wX,w^{-1}Y\).
Write \(X^2=\lambda,\ Y^3=\mu\). In the second row one needs
\(w^2\lambda=w^3\mu^{-1}\), so \(w=\lambda\mu\). The last two rows
require \(w^2=\lambda^{-1}\) and \(w^3=\mu\), respectively. Each has
a unique solution. Substitution in Proposition~\ref{prop:lift} gives
the indicated powers, all prime to \(|Z|\).
\end{proof}

For the linear and unitary groups with \(\gcd(n,42)=1\), the order of
the scalar kernel divides \(n\). One can first choose \(X^2=Y^3=1\)
uniquely and write \(XY=tB\), where \(B^7=1\) and \(t\in Z\) is the
unique seventh root of \((XY)^7\) in \(Z\). Thus \(u=t^{-42}\).
The strict case is \(t=1\).

\begin{example}
For \(|Z|=3\) a nonidentity \(\beta\) in the third row gives a second
generator of order nine. This possibility enters the analysis of
split \(E_6\) in characteristic seven. For \(|Z|=2\) a nonidentity
\(\gamma\) gives a first generator of order four, as in the
construction for \(E_7\) in odd characteristic.

A single group can exhibit both behaviours with respect to strict
lifting. In \(\mathrm{SU}_{19}(512)\) the centre has order
\(\gcd(19,513)=19\). There is a strict generating pair and also a
generating pair of type \((2,57,7)\) projecting to a Hurwitz pair
\cite[Theorem 2 and Section 7.3]{P3}. In the latter case the third
row gives \(u=\beta^{14}\ne1\) since \(\beta\) has order 19. The
two images cannot even be simultaneously conjugate in the simple
quotient, since \(u\) is invariant under simultaneous conjugation.
\end{example}

\subsection{Reductions in small rank}
By the classification of finite simple groups \cite{Wil}, after the
cyclic groups we have to consider the alternating groups, the 26
sporadic groups and the groups of Lie type, with the Tits group
included. For the ranges in Section~\ref{sec:tables} the following
reductions apply at the simple group level \cite[Chapters 1 and 3]{Wil}.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Name & Equivalent name\\
\midrule
\(\mathrm{PSU}_2(q),\ \mathrm{PSp}_2(q),\ \mathrm P\Omega_3(q)\)
  & \(\mathrm{PSL}_2(q)\)\\
\(\mathrm P\Omega^-_4(q)\) & \(\mathrm{PSL}_2(q^2)\)\\
\(\mathrm P\Omega_5(q)\) & \(\mathrm{PSp}_4(q)\)\\
\(\mathrm P\Omega^+_6(q),\ \mathrm P\Omega^-_6(q)\)
  & \(\mathrm{PSL}_4(q),\ \mathrm{PSU}_4(q)\), respectively\\
\(\mathrm P\Omega_{2m+1}(q)\), \(q\) even, \(m\ge3\) & \(\mathrm{PSp}_{2m}(q)\)\\
\bottomrule
\end{tabular}
\end{center}
Plus type in dimension four has two factors and contributes no new
simple group. To see the last row, the polar form has a radical line
on which the quadratic form is nonzero. An isometry fixes this line
pointwise and induces a symplectic map on the quotient. Conversely,
normalize a radical vector \(e\) by \(Q(e)=1\) and lift the symplectic
map to a complement. The difference between the two quadratic forms
on the complement has zero polarization. It is the square of a linear
functional since the field is perfect. Adding that functional times
\(e\) to the chosen images gives the unique isometric lift.

In odd characteristic, the order formulas for the two families agree,
giving
\[
 |\mathrm{PSp}_{2m}(q)|=|\mathrm P\Omega_{2m+1}(q)|
   =\tfrac12 q^{m^2}\prod_{j=1}^m(q^{2j}-1).
\]
For \(m=3,q=5\), the table in Section~\ref{sec:forms} gives the
different answers in the introduction. In even characteristic
dimension 25 over the binary field corresponds to \(\mathrm{PSp}_{24}(2)\),
a negative case. From dimension 27 onwards every odd dimension over
an even field is in the positive symplectic range. This proves the
qualification after Theorem~\ref{thm:bounds}, given its symplectic
and odd-field orthogonal assertions.

\subsection{Exceptional isomorphisms}
Here a prime denotes a derived subgroup. In the order checks, seven
does not divide the indicated order.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Simple group & Answer & Check\\
\midrule
\(A_5\cong\mathrm{PSL}_2(4)\cong\mathrm{PSL}_2(5)\)& No & order 60\\
\(\mathrm{PSL}_2(7)\cong\mathrm{PSL}_3(2)\)& Yes & both linear criteria\\
\(A_6\cong\mathrm{PSL}_2(9)\cong\mathrm{PSp}_4(2)'\)& No & order 360\\
\(A_8\cong\mathrm{PSL}_4(2)\)& No & both criteria\\
\(\mathrm{PSU}_4(2)\cong\mathrm{PSp}_4(3)\)& No & order 25920\\
\(G_2(2)'\cong\mathrm{PSU}_3(3)\)& No & unitary criterion\\
\({}^2G_2(3)'\cong\mathrm{PSL}_2(8)\)& Yes & \(p=2,\ f=3\)\\
\bottomrule
\end{tabular}
\end{center}
Thus the overlaps do not require any extra cases or any choice
between conflicting answers.

\section{Earlier results and the low-rank families}\label{sec:prior}

We establish the entries of Section~2 for the alternating and sporadic groups,
the projective special linear groups of degree two and five families of
exceptional groups. At small field orders we must also account for simple
derived groups and exceptional isomorphisms.

Throughout this section \(q=p^f\) is the order of the field. We pass freely
between a Hurwitz generating pair \(x,y\) and the generating triple
\(x,y,z\) with \(z=(xy)^{-1}\). Recall two properties of the orientation-preserving
triangle group
\[
 \Delta=\langle X,Y\mid X^2=Y^3=(XY)^7=1\rangle.
\]
In any nontrivial quotient the images of \(X,Y,XY\) have orders
\(2,3,7\), respectively. Indeed, if any of the three becomes trivial,
the other two do as well. Also, \(\Delta\) is perfect. In its abelianization
the order of \(XY\) divides both six and seven. In particular, \(\Delta\)
has no nontrivial soluble image.

\subsection{Alternating groups}\label{sec:prior-alt}

\begin{proposition}[Higman and Conder]\label{prop:prior-alt}
For \(n\ge 5\), the group \(A_n\) is Hurwitz exactly when \(n\) lies outside
the following list. Both endpoints of each interval are included.
\end{proposition}

\begin{center}
\begin{tabular}{@{}rl@{}}
\toprule
Range & Excluded degrees\\
\midrule
\(5\)--\(34\) & \(5\)--\(14\), \(16\)--\(20\), \(23\)--\(27\), \(30\)--\(34\)\\
\(35\)--\(69\) & \(38\)--\(41\), \(44\), \(46\)--\(48\), \(53\)--\(55\), \(59\)--\(62\), \(67\)--\(69\)\\
\(70\)--\(104\) & \(74\)--\(76\), \(82\), \(83\), \(89\), \(90\), \(95\), \(97\), \(103\), \(104\)\\
\(105\)--\(167\) & \(110\), \(111\), \(118\), \(125\), \(131\), \(139\), \(146\), \(167\)\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
Higman's construction with Conder's bound covers all \(n\ge168\)
\cite[final theorem]{Con80}, \cite[p.~182]{Con85},
\cite[p.~208, Proposition~7]{Con87}. To see how the reflection
representations give the desired epimorphisms, suppose that the images of
the three reflections \(a,b,c\) generate \(S_n\) and satisfy
\((ab)^2=(bc)^3=(ca)^7=1\). The image of the even-length words is
\(\langle ab,bc\rangle\) and has index at most two. Since \((ab)(bc)=ac\),
this image is a quotient of \(\Delta\), hence perfect. It lies in
\([S_n,S_n]=A_n\), and the index bound gives equality.

For \(5\le n\le167\), Conder \cite[p.~182]{Con85} lists 90 degrees in
the case \(R=168\). In the case \(R=84\) he includes all the corresponding
alternating groups among the Hurwitz groups and adds the eleven degrees
\[
 15,\ 21,\ 29,\ 43,\ 45,\ 51,\ 66,\ 80,\ 81,\ 88,\ 96.
\]
These disjoint lists account for the 101 degrees outside the table.

Two details of the exclusion list merit attention. The omission of \(139\)
in \cite{Con80} was corrected in \cite[p.~182]{Con85} and
\cite[p.~208, following Proposition~7]{Con87}. Also, the count of 64
exceptions among degrees 1 through 167 in \cite[Proposition~7]{Con87}
differs from the count obtained from the individual entries. There are
\(163-101=62\) exceptions with \(n\ge5\), or 66 if one includes \(1,2,3,4\).
We give a separate verification of the exclusions.

Write \(\operatorname{ind}(g)\) for the degree of a permutation minus the
number of its cycles, including fixed points. If \(\langle x,y\rangle\)
is transitive on \(n\) points, then
\[
 \operatorname{ind}(x)+\operatorname{ind}(y)+\operatorname{ind}(z)\ge 2n-2.
\]
Indeed, factor \(x,y,z\) in turn into the minimum possible numbers of
transpositions. The sum of the indices counts all these transpositions.
The graph with one edge for each transposition is connected by transitivity.
Multiply the transpositions in order, starting at the identity. An edge
joining two distinct components of the graph formed so far necessarily
joins two cycles of the current permutation. There are at least \(n-1\)
such joins. The final product is the identity, so there are as many splits
as joins.

The involution is even. Thus the orders \(2,3,7\) give the necessary
inequality
\[
 2\lfloor n/4\rfloor+2\lfloor n/3\rfloor+6\lfloor n/7\rfloor\ge 2n-2.
\]
It fails for 53 entries in the table. For instance, at \(n=139\) the
left side is \(68+92+114=274<276\). The other nine entries all give
equality, forcing the numbers of fixed points of \(x,y,xy\) to be
\(n\bmod4,n\bmod3,n\bmod7\), respectively.

Here is an exhaustive check of these nine degrees. Label the points from
\(0\) to \(n-1\), composing permutations as functions. Take the 3-cycles
of \(y\) to be \((3j,3j+1,3j+2)\) for \(0\le j<\lfloor n/3\rfloor\),
with all other points fixed. Use \(w=yx\), conjugate to \(xy\).
Initially mark only the first 3-cycle of \(y\) and leave \(x\) entirely
undefined. The marked set is always a union of \(y\)-cycles, and the
partial assignment for \(x\) consists of disjoint transpositions and
fixed points on that set.
\begin{enumerate}
\item Draw the known arrows \(i\longmapsto y(x(i))\) on marked points.
Every vertex has indegree and outdegree at most one. Discard the branch
if a closed cycle has length outside \(\{1,7\}\), an open path has at
least seven edges, or \(x\) or \(w\) has too many fixed points.
\item If an open path remains, select the end \(i\) of a longest such
path, breaking ties by taking the largest end label. An isolated vertex
counts as a path of length zero. Set \(x(i)=j,\ x(j)=i\) and recurse for
each of the following \(j\). Use all the open ends, including \(i\),
and the least unmarked label of each available \(y\)-cycle length.
In the latter case mark its whole \(y\)-cycle.
\item When no open path remains, accept a leaf for further testing only
if all points are marked and all three fixed-point counts agree with the
prescribed values. For \(k=2,3,4\) in turn, start with
\((0,1,\ldots,k-1)\) and close under \(x,y\) acting componentwise.
If the orbit has fewer than \(n(n-1)\cdots(n-k+1)\) elements, record
this first failure and stop testing the leaf.
\end{enumerate}

The undefined marked points are exactly the open ends. Among unmarked
points we can permute cycles of the same length and rotate each 3-cycle
without disturbing \(y\) or the assignments made so far. This proves
the sufficiency of the choices in step~2. If all paths close before all
points are marked, the marked points form a proper invariant set.
Finally, \(A_n\) acts transitively on ordered tuples of \(k\) distinct
points for \(k\le n-2\), since a transposition on two unused points
can correct the parity of a permutation. Thus each recorded failure
rules out generation of \(A_n\).

\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
& & \multicolumn{3}{c}{First failure on ordered tuples}\\
\cmidrule(l){3-5}
Degree & Leaves & Pairs & Triples & Quadruples\\
\midrule
7 & 12 & 0 & 12 & 0\\
8 & 6 & 0 & 6 & 0\\
9 & 9 & 0 & 0 & 9\\
14 & 72 & 36 & 36 & 0\\
16 & 0 & 0 & 0 & 0\\
24 & 8 & 8 & 0 & 0\\
30 & 225 & 135 & 90 & 0\\
44 & 399 & 273 & 126 & 0\\
60 & 135 & 135 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}

The counts are of leaves with the stated starting convention, without
taking a further quotient by simultaneous conjugacy. In each row the
three failure counts sum to the number of leaves. This proves all nine
remaining exclusions.
\end{proof}

\subsection{Sporadic simple groups}\label{sec:prior-sporadic}

\begin{proposition}[Woldar, R.~A. Wilson and others]\label{prop:prior-sporadic}
Exactly twelve of the twenty-six sporadic simple groups are Hurwitz.
They appear in the middle column.
\end{proposition}

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Family & Hurwitz & Remaining groups\\
\midrule
Mathieu & None & \(M_{11},M_{12},M_{22},M_{23},M_{24}\)\\
Janko & \(J_1,J_2,J_4\) & \(J_3\)\\
Conway & \(\mathrm{Co}_3\) & \(\mathrm{Co}_1,\mathrm{Co}_2\)\\
Fischer & \(\mathrm{Fi}_{22},\mathrm{Fi}_{24}'\) & \(\mathrm{Fi}_{23}\)\\
Other & \(\mathrm{He},\mathrm{Ru},\mathrm{HN},\mathrm{Ly},\mathrm{Th},\mathbb M\)
 & \(\mathrm{HS},\mathrm{McL},\mathrm{Suz},\mathrm{O'N},\mathbb B\)\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
For a product-one generating triple with orders \(l,m,n\), Wilson
\cite[p.~9, Table~2 and the conclusion following it]{Wil01} gives the
orders attaining the maximum of \(1/l+1/m+1/n\) in each group. The twelve
groups in the middle column attain this maximum at \((2,3,7)\). In each
of the other fourteen groups the minimum of \(1-1/l-1/m-1/n\) is strictly
greater than \(1/42\). See also \cite[Section~2, p.~3]{Con10}.

Here \(\mathrm{Fi}_{24}'\) denotes the simple derived group, and
\(\mathrm{Suz}\) is the sporadic group of Suzuki. The Suzuki groups of
Lie type are treated below. For earlier work see \cite{Wol91}. Wilson
\cite{Wil01} proves the assertion for the Monster \(\mathbb M\) and
identifies the sources for the genera of \(\mathrm{Fi}_{23}\) and the
Baby Monster \(\mathbb B\) after his Table~2.
\end{proof}

\subsection{Degree two and small isomorphisms}\label{sec:prior-psl}

\begin{proposition}[Macbeath]\label{prop:prior-psl}
For \(q=p^f\ge4\), the group \(\mathrm{PSL}_2(q)\) is Hurwitz precisely
in the following cases.
\[
\begin{array}{c|c}
\text{Characteristic}&\text{Exponent}\\ \hline
p=7\ \text{or}\ p\equiv\pm1\pmod 7& f=1\\
p\equiv\pm2,\pm3\pmod 7& f=3
\end{array}
\]
\end{proposition}

\begin{proof}
For the criterion see Macbeath \cite{Mac69} and the explicit equivalence
in \cite[p.~9, Theorem~2.7]{JZ20}. We include a trace-field argument to
explain why the exponents must take exactly these values.

\emph{Necessity.}
Lift a generating pair to \(X,Y\in\mathrm{SL}_2(q)\).
The eigenvalues of a semisimple element are reciprocal, and its
projective order is the order of their ratio. For an element of
projective order \(p\), a lift is a nonscalar matrix with a repeated
eigenvalue. It follows that \(\operatorname{tr}X=0\) and
\(\operatorname{tr}Y=\pm1\). Change the sign of \(Y\) if necessary
so that \(\operatorname{tr}Y=1\).

Put \(t=\operatorname{tr}(XY)\). If \(p=7\), then \(t=\pm2\).
Otherwise \(t=\pm(\zeta+\zeta^{-1})\) for a primitive seventh root of
unity \(\zeta\). A power of Frobenius fixes this sum exactly when it
preserves the unordered pair of roots of \(T^2-(\zeta+\zeta^{-1})T+1\).
In this case
\[
 [\mathbb F_p(t):\mathbb F_p]=
   \min\{d>0:p^d\equiv\pm1\pmod7\}\in\{1,3\}.
\]
The Cayley--Hamilton identities for \(X,Y,X+Y\) yield
\[
 X^2=-I,\qquad Y^2=Y-I,\qquad YX=-XY+X+tI.
\]
Consequently the \(\mathbb F_p(t)\)-span of \(I,X,Y,XY\) is closed under
right multiplication by \(X\) and by \(Y\), and every trace on that
span belongs to \(\mathbb F_p(t)\). The projective image is the full
group, so every determinant-one matrix agrees up to a central sign
with a word in \(X,Y\). The matrices
\(\left(\begin{smallmatrix}a&-1\\1&0\end{smallmatrix}\right)\)
realize every \(a\in\mathbb F_q\) as a trace. Thus \(\mathbb F_p(t)=
\mathbb F_q\), proving necessity.

\emph{Sufficiency in odd characteristic.}
Take \(t=2\) for \(p=7\) and \(t=\zeta+\zeta^{-1}\) otherwise. The table
ensures that \(t\in\mathbb F_q^\times\). Set
\[
 X=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 Y=\begin{pmatrix}a&b\\b-t&1-a\end{pmatrix}.
\]
The condition \(\det Y=1\) reads
\[
 (2a-1)^2+(2b-t)^2=t^2-3.
\]
For \(S=\{u^2:u\in\mathbb F_q\}\), each of \(S\) and \(t^2-3-S\)
has \((q+1)/2\) elements. Their intersection gives a solution.
Since \(\operatorname{tr}(XY)=t\ne0\) and \(\operatorname{tr}X=0\),
the matrix \(Y\) is nonscalar. Also \(XY\) is nonscalar, since
\(\operatorname{tr}Y=1\) and \(\operatorname{tr}X^{-1}=0\).
The three projective orders are therefore \(2,3,7\).
In characteristics three and seven the relevant matrix with a repeated
eigenvalue represents a nonidentity unipotent element.

The projective image is perfect and contains an element of order seven.
Dickson's subgroup classification \cite[p.~4, Section~2.3]{Gar} leaves
only proper subfield subgroups after the soluble groups and
\(A_4,S_4,A_5\) have been excluded. There are no proper subfields if
\(f=1\). If \(f=3\), any such subgroup has order dividing \(p(p^2-1)\),
which is prime to seven in the second row of the table. This proves
generation.

\emph{Sufficiency in characteristic two.}
Only \(q=8\) occurs. Take \(u^3+u+1=0\) and put
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 Y=\begin{pmatrix}0&u^2\\u^2+u+1&1\end{pmatrix}.
\]
Both determinants are one, and the orders of \(X\) and \(Y\) are two
and three. The trace \(t=1+u\) of their product satisfies
\(t^3+t^2+1=0\). If \(r\) is an eigenvalue of \(XY\), then
\(t=r+r^{-1}\ne0\) and
\[
 1+r+\cdots+r^6=r^3(t^3+t^2-2t-1)=0.
\]
Thus \(XY\) has order seven. The order of \(H=\langle X,Y\rangle\)
is divisible by 42, so its index in the simple group \(\mathrm{PSL}_2(8)\)
of order 504 divides 12. If \(H\) were proper, the coset action would
be faithful and have degree at least seven. The index would be 12 and
\(|H|=42\). Its Sylow 7-subgroup would be normal, with quotient of
order six, making \(H\) soluble. This contradicts perfectness.
\end{proof}

\emph{Strict generation and small isomorphisms.}
In odd characteristic the only involution in \(\mathrm{SL}_2(q)\) is
the central matrix \(-I\), since both eigenvalues must be \(-1\). It
cannot generate the group together with a single element of order three.
In even characteristic the centre is trivial. Thus, for \(q\ge4\),
the group \(\mathrm{SL}_2(q)\) itself is Hurwitz just for \(q=8\).
The same assertion holds for \(\mathrm{SU}_2(q)\cong\mathrm{SL}_2(q)\).

The groups \(\mathrm{PSL}_2(2)\) and \(\mathrm{PSL}_2(3)\) are not simple.
Among the small isomorphisms \cite[pp.~4--5]{Mul} we have
\[
\begin{aligned}
 \mathrm{PSL}_2(4)&\cong\mathrm{PSL}_2(5)\cong A_5,\\
 \mathrm{PSL}_2(9)&\cong\mathrm{PSp}_4(2)'\cong A_6,\\
 \mathrm{PSL}_4(2)&\cong A_8.
\end{aligned}
\]
These groups are all excluded by Proposition~\ref{prop:prior-alt}.
The group \(\mathrm{PSL}_2(7)\cong\mathrm{PSL}_3(2)\) is Hurwitz.
The order of \(\mathrm{PSU}_4(2)\cong\mathrm{PSp}_4(3)\) is prime to
seven. In general, \(\mathrm{PSp}_2(q)\), and also
\(\mathrm P\Omega_3(q)\) for odd \(q\), are isomorphic to
\(\mathrm{PSL}_2(q)\). Finally,
\(\mathrm P\Omega_4^-(q)\cong\mathrm{PSL}_2(q^2)\) is always excluded,
since the field exponent \(2f\) is even.

\subsection{\texorpdfstring{\(G_2\)}{G2}, the Suzuki groups and the small Ree groups}
\label{sec:prior-g2}

In citing Malle we use the journal pagination for \cite{Mal90} and the
author's pagination for \cite{Mal95}. For an ordered triple of classes
\(C=(C_1,C_2,C_3)\), set
\[
 n_G(C)=\frac{\bigl|\{(x,y,z)\in C_1\times C_2\times C_3:xyz=1\}\bigr|}{|G|}.
\]
Each orbit under simultaneous conjugation contributes
\(1/|C_G(x,y,z)|\). If \(G\) is centreless, each generating orbit
contributes one. A strict upper bound below \(n_G(C)\) for the contribution
from proper subgroups therefore proves generation. Conversely, if
subtracting the contributions of known, pairwise distinct nongenerating
orbits leaves a remainder less than one, there is no generating orbit.
We use the class labels of the respective sources.

\begin{proposition}[Malle]\label{prop:prior-g2}
For \(q\ge3\), the simple group \(G_2(q)\) is Hurwitz if and only if
\(q\ge5\). The simple derived group \(G_2(2)'\) is not Hurwitz.
\end{proposition}

\begin{proof}
The assertion for \(q\ge3\) is \cite[p.~349, Theorem~1]{Mal90}.
Propositions~3, 4, 6 and 7 on pp.~351--355 of that paper treat,
respectively, \(p\notin\{2,3,7\}\), \(q=2^f\ge8\), \(q=3^f\ge9\)
and all powers of seven. Proposition~8 on pp.~355--356 excludes
\(q=3,4\). For \(G_2(4)\) the two nonzero candidate counts are
1 and 16. The first comes from \(\mathrm{PSL}_2(7)\). The second
is the sum of 10 from \(J_2\) and 6 from \(\mathrm{PSL}_2(13)\).
We will use this decomposition again in
Proposition~\ref{prop:prior-triality}. The corollary on p.~350 concerns
generation by elements of orders two and three without imposing the
order of the product.

The nonsimple group at \(q=2\) has derived group
\(G_2(2)'\cong\mathrm{PSU}_3(3)\) \cite{AtlU}. We check this group
separately. Since \(\gcd(3,4)=1\), we can work in
\(\mathrm{SU}_3(3)\). Put \(K=\mathbb F_3[i]\), where \(i^2=-1\)
and \(\overline{a+bi}=a-bi\). Use the Hermitian form
\(h(u,v)=u\cdot\overline v\) on \(K^3\), and set
\[
 L=\{u\in K^3:h(u,u)=1\},\qquad
 \mathcal U=\left\{\begin{pmatrix}u\\v\\\overline{u\times v}\end{pmatrix}
     :u,v\in L,\ h(u,v)=0\right\}.
\]
Here \(u\times v\) is the vector of signed minors of the first two rows.
The third row is perpendicular to both, and its Hermitian norm is their
Gram determinant. This also gives determinant one for the whole matrix.
Conversely the orthogonal complement of the first two rows is a line,
so the determinant fixes the third row uniquely. Thus
\(\mathcal U=\mathrm{SU}_3(3)\).

For \(j=2,3\), let \(U_j=\{a\in\mathcal U:a\ne I,\ a^j=I\}\).
Fix \(x=\operatorname{diag}(1,-1,-1)\) and put
\[
 \begin{aligned}
  T&=\{y\in U_3:(xy)^7=I\},\\
  H_0(y)&=\{I\},&
  H_{r+1}(y)&=H_r(y)\cup H_r(y)x\cup H_r(y)y.
 \end{aligned}
\]
Run through the \(9^3\) vectors in \(K^3\) to form \(L\) and then
test all pairs in \(L\) for orthogonality. For each resulting
\(a\in\mathcal U\), test \(a^2,a^3\) and collect
\(ax\overline a^{\,\mathsf T}\). The counts are
\[
 |\mathcal U|=6048,\quad
 |U_2|=\bigl|\{ax\overline a^{\,\mathsf T}:a\in\mathcal U\}\bigr|=63,
 \quad |U_3|=728,\quad |T|=192.
\]
All involutions are therefore conjugate to \(x\).
For every \(y\in T\), iterate until \(H_{r+1}(y)=H_r(y)\).
The stable set is \(\langle x,y\rangle\), since inverses in a finite
group are positive powers. All 192 sets have cardinality 168, which
excludes generation.
\end{proof}

\begin{proposition}[Suzuki groups]\label{prop:prior-suzuki}
For \(q=2^{2m+1}\), \(m\ge1\), the group \({}^2B_2(q)\) is not Hurwitz.
\end{proposition}

\begin{proof}
The order is \(q^2(q^2+1)(q-1)\)
\cite[p.~3, Theorem~2.1(1), equation~(2.8)]{Baa}.
Since \(q\equiv-1\pmod3\), none of the factors is divisible by three.
The group at \(q=2\) has order 20 and is not simple.
\end{proof}

\begin{proposition}[Small Ree groups, Malle and Jones]\label{prop:prior-smallree}
For \(q=3^{2m+1}\), \(m\ge1\), the group \({}^2G_2(q)\) is Hurwitz.
So is the simple derived group \({}^2G_2(3)'\).
\end{proposition}

\begin{proof}
Malle \cite[p.~349, Theorem~2, and p.~354, Proposition~5]{Mal90}
obtains generating triples by taking one of the two nonrational classes
of elements of order three. Both results start at \(m=1\), so they
include \(q=27\). For an independent result see \cite{Jon94}, also
discussed in \cite[Section~2 and reference~23]{Con10}.
At \(q=3\) the group fails to be perfect, but
\({}^2G_2(3)'\cong\mathrm{PSL}_2(8)\)
\cite[p.~354, end of Proposition~5]{Mal90}.
Apply Proposition~\ref{prop:prior-psl}.
\end{proof}

\subsection{The triality groups, the large Ree groups and the Tits group}
\label{sec:prior-triality}

\begin{proposition}[Triality groups, Malle]\label{prop:prior-triality}
For every prime power \(q=p^f\), the simple group \({}^3D_4(q)\) is
Hurwitz if and only if \(p\ne3\) and \(q\ne4\).
In particular, \({}^3D_4(2)\) is Hurwitz.
\end{proposition}

\begin{proof}
This is \cite[p.~1, Theorem~2(a)]{Mal95}. In the triality case Malle
uses \(q\) for the base field order, as we do. The twist of order three
imposes no divisibility condition on \(f\). Theorem~1 on the same page
only gives a quotient of the modular group. We recall the four cases
in the proof of Theorem~2(a).
\begin{enumerate}
\item For \(p\notin\{2,3,7\}\), Proposition~1 on pp.~3--5 uses
Tables~1 and 2 for the regular class of elements of order seven. At
\(q=5\), the structure constant is 40 and the contribution from proper
subgroups is at most 30. The case \(q=25\) is treated separately.
\item For \(p=7\), Proposition~2 on p.~5 uses a unipotent class of
order seven and Table~3.
\item For \(p=3\), Proposition~3 on p.~6 shows that all candidate
triples in Table~4 arise from \(G_2(q)\). Passing to the larger group
requires adjusting the weights for the increase in the order of the
common centralizer.
\item For \(p=2\), Proposition~4 on p.~7 gives the constant 3 with no
corresponding proper images at \(q=2\), and uses the bounds in Table~5
for \(q\ge8\).
\end{enumerate}

It remains to explain the two candidate class triples at \(q=4\).
The first has normalized count 5. The outer automorphism group of
order six preserves this class triple and acts freely on the inner
orbits of generating triples. Indeed, an automorphism preserving such
an orbit can be composed with an inner automorphism to fix generators
pointwise. The composite is the identity. A single generating orbit
would therefore force a contribution of at least six. For the other
class triple the entire count of 16 comes from proper images in
\(G_2(4)\). Here one combines the decomposition \(10+6\) in
\cite[Section~6]{Mal90} with the centralizer calculation in
\cite[p.~7, Proposition~4]{Mal95}.
\end{proof}

\begin{proposition}[Large Ree groups, Malle]\label{prop:prior-largeree}
Let \(q=2^f\) with \(f=2m+1\) and \(m\ge1\). The group \({}^2F_4(q)\)
is Hurwitz exactly when \(m\equiv1\pmod3\), or equivalently
\(f\equiv3\pmod6\). The smallest such \(q\) is 8.
\end{proposition}

\begin{proof}
Malle \cite[Section~2, pp.~7--8]{Mal95} denotes the field order by
\(q^2\). With \(q\) denoting the field order, the group has order
\[
 q^{12}(q-1)(q^3+1)(q^4-1)(q^6+1).
\]
As two has order three modulo seven, both \(q^3+1\) and \(q^6+1\)
are congruent to two modulo seven. The remaining factors supply a factor
of seven exactly when \(q\equiv1\pmod7\), that is, \(3\mid 2m+1\).

For sufficiency we use \cite[p.~1, Theorem~2(b), and pp.~8--10,
Proposition~5]{Mal95}. For the class triple \((2\mathrm B,3\mathrm A,
7\mathrm A)\) the normalized count in our notation is
\[
 q^2+q+1+\frac{1}{q^2-1}.
\]
The parabolic contribution is at most \(q+1+1/(q-1)\) by Table~6,
including both cases of lifting through the unipotent radical on
pp.~9--10. Apart from subfield groups, the three remaining contributions
sum to at most seven. For a prime \(\ell\mid f\), put
\(q_0=q^{1/\ell}\). The subfield contribution for \(\ell\) is at most
\(4q_0^2/3\). Since each \(\ell\ge3\) and \(f\le 2^{f-1}=q/2\), the
total subfield contribution is at most
\[
 \frac43 f q^{2/3}\le\frac23q^{5/3}\le\frac13q^2.
\]
For \(q\ge8\) we have \(q^2/3+7+1/(q-1)<q^2\). The bound for all
proper subgroups is therefore strictly below the normalized count,
including at \(q=8\). This gives a generating triple.
\end{proof}

\begin{proposition}[Tits group]\label{prop:prior-tits}
The simple group \({}^2F_4(2)'\) is not Hurwitz.
\end{proposition}

\begin{proof}
Its order \(17\,971\,200=2^{11}3^3 5^2 13\) \cite{AtlT} is prime
to seven. Alternatively one can substitute \(q=2\) in the order formula
for the ambient group. The Tits group is the derived group of this
nonsimple group. We list it separately from the 26 sporadic groups
of Proposition~\ref{prop:prior-sporadic} and the simple members of
the family in Proposition~\ref{prop:prior-largeree}.
\end{proof}

\section{The classical families and their sharp uniform bounds}\label{sec:classical}

\subsection{Where the uniform constructions begin}\label{cl:uniform}

For each family we must establish two different assertions. We must
prove that every admissible dimension from the proposed bound onwards
works over every field under consideration. We must also find a field
where the preceding admissible dimension fails. There need be no
monotonicity below the bound. For instance, both orthogonal groups of
even dimension work over every field in dimensions \(20\) and \(22\),
yet each has a counterexample in dimension \(24\).

Write \(q=p^f\) with \(p\) prime and \(f\geq 1\). Throughout this section
\(n\) is the natural dimension. The unitary groups act on a space over
\(\mathbb F_{q^2}\). We use the matrix groups
\(\mathrm{SL},\mathrm{SU},\mathrm{Sp}\) and \(\Omega\), where
\(\Omega\) is the derived group of the full isometry group of the
quadratic form. We pass to the corresponding simple groups by dividing
by the full centre. A \emph{strict generating pair} of the matrix group
generates that group and satisfies
\[
             (|X|,|Y|,|XY|)=(2,3,7).
\]

The table shows how we prove the positive assertion of Theorem~B.
The middle column gives the range in which we use separate arguments
for particular dimensions or intervals. The last column marks the start
of the uniform argument used here. Some of the cited results cover
larger ranges. Intervals include both endpoints and respect the
dimension parity in the first column.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Family & Separate arguments & Uniform argument from\\
\midrule
Linear & \(32\)--\(251\) & \(252\)\\
Unitary & \(39\)--\(657\) & \(658\)\\
Symplectic, even \(n\)& \(26\)--\(628\)&\(630\)\\
Orthogonal, odd \(n\), odd \(q\)&\(25\)--\(663\)&\(665\)\\
Orthogonal, even \(n\), plus type&\(26\)--\(64\)&\(66\)\\
Orthogonal, even \(n\), minus type&\(26\)--\(384\)&\(386\)\\
\bottomrule
\end{tabular}
\end{center}

We prove the criteria below the bounds at the same time, and then
give independent proofs of the six exclusions in Theorem~B.
The pair may vary with \(n\) and \(q\), but at any one parameter the
triangle relations and generation must hold for the \emph{same pair}.
By Section~3, if \(X,Y\) generate the matrix group and
\(X^2,Y^3,(XY)^7\) are central, the images have the required exact
orders in the nontrivial simple quotient. The normalized lifts of Section~3
share the central value
\[
                  X_0^2=Y_0^{-3}=(X_0Y_0)^7=u.
\]
For \(u=1\) the normalized pair is itself a strict generating pair.
A value \(u\ne 1\) for one projective pair leaves open the possibility
of a strict lift of some other pair. A negative conclusion for the
simple quotient will always use an exclusion covering all admissible
lifts.

\subsection{Linear and unitary groups in dimensions at most seven}
\label{cl:small}

Proposition~\ref{prop:prior-psl} settles dimension two. For dimensions three through
seven we use the classification in \cite[Theorem~1.3]{PTB} of the
finite simple Hurwitz groups with an absolutely irreducible
projective representation of degree at most seven. The natural modules
give such representations. Indeed, subtracting the identity from the
elementary transvections in the special linear group gives the
off-diagonal matrix units. For the standard Hermitian form the
determinant-one diagonal group with norm-one entries has distinct
characters on the coordinate lines. Its order is prime to \(p\), and
the alternating group permutes the lines transitively. This proves
absolute irreducibility in the unitary case as well.

Using the isomorphisms of Section~3 and the field parameters in
\cite[Theorem~1.3(i)--(iv)]{PTB}, we obtain just
\(\mathrm{PSL}_3(2)\cong\mathrm{PSL}_2(7)\) in dimensions three and
four. In dimensions five, six and seven take, respectively,
\[
          m=o_5(p)o_7(p^2),\qquad m=o_9(p),\qquad m=o_{49}(p),
\]
where \(o_a(b)\) denotes the multiplicative order of \(b\) modulo
\(a\). First set aside the cases in which an order is undefined, namely
\(p=5,7\) in dimension five, \(p=3\) in dimension six and \(p=7\)
in dimension seven. Among these only \(\mathrm{PSU}_5(49)\) occurs.
The matrix field in the exceptional case of \cite{PTB} has order
\(7^4\), so the unitary parameter here is \(49\).

In all remaining cases the linear condition is that \(m\) be odd
and \(f=m\), and the unitary condition is that \(m\) be even and
\(2f=m\). These are equalities of minimal fields of realization.
Divisibility alone would give a field embedding. In the unitary case
with \(m\) even and \(m\mid 2f\), the involution on the larger field
even restricts to the original involution only if \(2f/m\) is odd.
Even when the form is preserved, scalar extension cannot enlarge the
group generated by a fixed pair of matrices.

\subsection{The linear groups}\label{cl:linear}

\smallskip\noindent\textit{Dimensions \(8\) through \(31\).}\enspace
We use the projective criteria of \cite{P1A}. In dimensions \(8\)
through \(14\) these take account of both the central lift and the
minimal field of definition. In particular, the tests involving the
prime \(p\) in dimensions \(9\) and \(12\) cannot in general be made
with \(q\) in its place. Consider dimension \(12\). For \(q\) even
the criterion is \(3\mid f\). For \(q\) odd one first accepts all
\(q\equiv1\pmod 7\). Of the remaining parameters, those with
\(q\equiv0,-1\pmod 7\) or \(f=1\) are decided by
\[
                    q\equiv1\pmod 8\quad\text{or}\quad q\equiv1\pmod 9.
\]
This test includes the square fields satisfying its hypotheses.
Only outside both cases does one require \(f=2\) and apply the
conditions on \(p\) in Section~2.3.

For \(n\geq15\), use the symbols \(A_i,B_j,C_7,D_j\) of Section~2.3.
A parameter class is specified by \(n\), its symbol and the actual
centre order \(z=\gcd(n,q-1)\). Here is a way to count precisely the
nonempty classes.
\begin{itemize}
\item[\(\bullet\)] In characteristic \(2,3\) or \(7\), iterate
\((p^f\bmod n,f\bmod6)\) starting at \(f=1\) and stop at the first
repeated state. This retains any initial terms before the cycle when
\(p\mid n\).
\item[\(\bullet\)] For all other primes, run through the odd residues modulo
\(\operatorname{lcm}(42,n)\) coprime to \(21\) and record the
distinct pairs of symbol and centre order. Every pair so obtained
can be realized. Indeed, if a representative and \(n\) have a prime
divisor \(\ell\) in common, then \(\ell\nmid42\) and the representative
is not \(1\) modulo \(\ell\). Change its component modulo the full
\(\ell\)-part of \(n\) to \(2\), leaving the other components and the
residue modulo \(42\) unchanged. The Chinese remainder theorem allows
this change, which preserves both the symbol and \(z\). After all
such changes the residue is coprime to the modulus. Dirichlet's
theorem gives a prime in this progression.
\end{itemize}

Of the \(532\) classes in dimensions \(15\)--\(31\), the theorem for
dimensions \(15\)--\(22\) in \cite{P1A} excludes \(37\) whole classes
and gives additional tests in nine classes. Proposition~6.1
of \cite{P1A} excludes a further \(15\) classes in dimensions \(23\)--\(31\).
The remaining \(532-37-9-15=471\) classes are unconditionally
positive. Combining the two lists gives precisely the two tables in
Section~2.3. For example, in dimension \(15\) with \(p=7\), we have
\(7\equiv1\pmod3\) and \(o_5(7)=4\). Thus \(z=15\) if \(4\mid f\),
and this whole class is positive. In all other cases \(z=3\), and
only then does the extra test for \(C_7\) apply. Hence
\[
 \mathcal H(\mathrm{PSL}_{15}(7^f))
 \quad\Longleftrightarrow\quad
 f=1\ \text{or}\ 3\mid f\ \text{or}\ 4\mid f .
\]
To check the simplifications of the nine conditional classes one can
fix \(n\) and \(p\) modulo \(M=\operatorname{lcm}(n,21,9,84)\) and
iterate the state
\[
                 (f\bmod6,\ \min(f,4),\ p^f\bmod M).
\]
It determines the next state and all the tests, distinguishing
\(f=1,2,3\) from all larger exponents.

\smallskip\noindent\textit{Dimensions \(32\) through \(251\).}\enspace
For \(32\leq n\leq50\), Theorem~L of \cite{P1B} gives
a generating pair over the prescribed field for at least one
normalized value in each class. Theorems~M and~H of the same paper
give strict generating pairs in the ranges \(51\leq n\leq100\)
and \(101\leq n\leq251\) used here. By the preceding enumeration the three ranges contain
\(670,1900,6287\) nonempty classes, respectively. Together they cover
\(2(251-32+1)=440\) combinations of dimension and field parity.

A further conclusion holds for the matrix groups in the first range.
The dimensions \(36,42,43,44,49,50\) account for \(195\) classes,
and fields of order a power of eight give eight more in dimensions
\(34,41,48\). Of the remaining \(467\) classes, \cite{P1B} treats
\(414\) in one group and \(53\) in another, giving strict generating
pairs directly in \(117\) and \(35\) classes, respectively. Thus
\(195+8+117+35=355\) entire classes already admit strict pairs.
We can also use the spectra distinguishing two inverse sets of
seventh roots and those with asymmetric multiplicities at the third
roots, as indicated in the table.
\begin{center}
\begin{tabular}{@{}lllr@{}}
\toprule
\(n\) & Symbols & \(z\) & Classes\\
\midrule
\(48\)& \(A_1,A_5\) and \(A_3,A_7\)& \(6\) and \(2\), respectively & 4\\
\(34,38,46\)& \(A_1,A_3,A_5,A_7\)& \(2\)&12\\
\(34,40,46,48\)& \(A_4,A_8\)& \(6\) for \(48\), otherwise \(2\)&8\\
\bottomrule
\end{tabular}
\end{center}
For each row the count in \cite{P1B} fixes \(u=1\) before removing
reducible pairs and other proper images from the simultaneous
conjugacy classes over the prescribed field. The resulting lower
bound is positive for every field in the row. Section~3 now gives
strict generation. The second row has no parity restriction on \(f\).
In the third row for \(n=40\), the condition \(z=2\) still excludes
\(5\mid q-1\). These \(24\) classes are pairwise disjoint and outside
the preceding \(355\). Thus at least \(379\) of the \(670\) classes
admit strict pairs throughout. There is also a strict generating pair
for \(\mathrm{SL}_{48}(3)\). This single field belongs to the class
\(B_1,\ z=2\) in characteristic three. The argument leaves open the
rest of this class and the class \(B_3,\ z=2\) in that dimension.

\smallskip\noindent\textit{Dimensions \(252\) and above.}\enspace
The set
\[
 D=\{36,42,57,77,115,135,136,142,144,165,180,187,195,216\}
\]
is a complete set of residues modulo \(14\). Write \(n=14m+d_0\)
with \(d_0\in D\). The construction in \cite[Corollary~1 and end of
Section~4]{LTW}, in the form given in \cite[pp.~300--301, (1) and the
following list]{V04}, applies for \(m=3\) or \(m\geq6\).
In the range \(252\leq n\leq286\) we have \(m\geq3\) since
\(d_0\leq216\). Taking \(m=4,5\) leaves just
\[
\begin{aligned}
 257&=187+70, & 265&=195+70,\\
 272&=216+56, & 286&=216+70.
\end{aligned}
\]
All four dimensions occur in \cite[Theorem~1.3]{V04}. For its ring
hypothesis take \(t=1\) over a prime field and a generator \(t\) of
the multiplicative group over a proper extension. The positive powers
of \(t\) span the field additively, and \(2t-t^2\ne0\), so some
positive power of \(2t-t^2\) is one. Over a field the elementary
matrices generate the special linear group. Finally,
\(216+5\cdot14=286\), so \(n\geq287\) forces \(m\geq6\).
This proves the assertion for the simple quotients from dimension
\(32\) and strict generation from dimension \(51\). We use the latter
bound only as a sufficient condition.

\subsection{A common index for three further families}\label{cl:common}

For the symplectic, unitary and orthogonal families we use the same
residues \(D\) as in Section~\ref{cl:linear}, now for a construction
index \(k\). In even dimension put \(n=2k\), and in odd dimension put
\(n=2k+7\). Let
\[
 I=\{14m+d_0:d_0\in D,\ m=9\ \text{or}\ m\geq12\}.
\]
For \(k\in I\), Lucchini and Tamburini
\cite[p.~534, Theorems~1 and~2 and the final remark on p.~546]{LT}
give strict generating pairs for
\(\mathrm{Sp}_{2k}(q),\Omega^+_{2k}(q),\mathrm{SU}_{2k}(q)\) over all
fields, and for \(\Omega_{2k+7}(q),\mathrm{SU}_{2k+7}(q)\) over odd
fields. In their notation \(m=3a+b\), with \(0\leq b\leq2\), and
one needs \(a\geq4\) or \((a,b)=(3,0)\). This last case accounts for
the isolated value \(m=9\).

Since \(216+7\cdot14=314\), the only possibilities for \(k\geq315\)
outside \(I\) have \(m=8,10,11\). For each such \(m\) keep the
offsets \(d_0\geq315-14m\). This gives the following complete list.
\begin{center}
\begin{tabular}{@{}rl@{}}
\toprule
 \(m\) & \(k\geq315\) outside \(I\)\\
\midrule
 \(8\)& \(328\)\\
 \(10\)& \(320,327,335,356\)\\
 \(11\)& \(319,334,341,349,370\)\\
\bottomrule
\end{tabular}
\end{center}
Let \(J\) consist of the nine entries in the last two rows. For
\(k\in J\) we have strict generating pairs from the simultaneous
three-position construction in \cite{P4A} for the symplectic groups,
the hyperbolic construction in \cite{P2A-I} for the even-dimensional
unitary groups, and the three-handle construction in \cite{P5A} for
the odd-dimensional orthogonal groups over odd fields. Together with
\cite{LT} these cover all \(k\geq329\). The separate construction for
rank \(328\) in \cite{P4A} lowers the symplectic starting point to
\(k=315\). In natural dimensions the arguments therefore apply from
\(630\), \(658\) and \(665\), respectively. For even-dimensional
orthogonal groups of plus type we shall use the shorter construction
of \cite{P5A} in Section~\ref{cl:orthogonal}.

\subsection{The unitary groups}\label{cl:unitary}

\smallskip\noindent\textit{Strict generation from dimension \(39\).}\enspace
In odd characteristic the three-row reflection theorem in
\cite{P2A-I} gives a progression of common difference \(42\) in each
residue class modulo \(42\). The largest initial term is \(384\), so
any missed dimension is at most \(384-42=342\). In even characteristic
the single-chain theorem for odd dimensions in \cite{P2A-I} applies to
\[
\begin{gathered}
 n=7+42g+36j+14b,\qquad 0\leq j\leq6,\quad 0\leq b\leq2,\\
 g\geq5+(j\bmod2)+\mathbf 1_{b>0}.
\end{gathered}
\]
For odd \(n\), division by two in
\(36j\equiv n-7\pmod{14}\) determines \(j\) modulo \(7\).
Reduction modulo \(42\) then determines \(b\) uniquely.
The largest possible first term is
\[
 217+\max_{0\leq j\leq6}\{36j+42(j\bmod2)\}
     +\max_{0\leq b\leq2}\{14b+42\mathbf1_{b>0}\}
 =217+222+70=509.
\]
Hence the last possible missed odd dimension is \(467\), giving
all odd dimensions from \(469\) on. With the even-dimensional argument
of Section~\ref{cl:common}, this proves strict generation for every
field once \(n\geq658\).

For \(49\leq n\leq657\) we use the long chains and their
shortenings from \cite{P2A-I}, and the finite graphs and nondegenerate
quotients from \cite{P2A-II}. Shortening requires the isolation of
local permutations. If \(L\) is the common fixed space in the quotient
construction, we use the actual dimension of
\(L^\perp/(L\cap L^\perp)\) and the generating property of the
induced pair there. The dimension lists in those two papers give
disjoint assignments to these two methods. For odd fields the
counts are \(546\) and \(63\), and for even fields they are \(525\)
and \(84\). Both add to \(657-49+1=609\). The lists themselves ensure
coverage, since the totals alone would allow overlaps.
Finally \cite[Theorem~S]{P2A-II} covers dimensions \(39\)--\(48\)
over every field. Each of these arguments gives strict generation in
the special unitary group.

\smallskip\noindent\textit{Dimensions \(8\) through \(38\).}\enspace
The low-dimensional criteria first take the actual centre order
\(z=\gcd(n,q+1)\), then form the union over the admissible lifts.
The following table assigns each case of Section~2.4 to a necessary
and sufficient criterion. Several of the positive directions use
Theorem~S just cited.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
\(n\)&Even \(q\)&Odd \(q\)\\
\midrule
\(8\)--\(18\), except \(17\)&\cite{P2B-II}&\cite{P2B-II}\\
\(17\)&\cite{P2B-II}&\cite{P2B-I}\\
\(19,23\)&\cite{P3}&\cite{P2B-I}\\
\(20,21,22\)&\cite{P2B-III}&\cite{P2B-III}\\
\(24\)--\(38\), except \(31\)&\cite{P2B-IV}&\cite{P2B-IV}\\
\(31\)&\cite{P2B-IV}&\cite{P2B-I}\\
\bottomrule
\end{tabular}
\end{center}
We spell out the combinations of conditions, writing \(d_j\) for
\(j\mid(q+1)\) and \(r=q\bmod7\) as before.

\begin{itemize}
\item[\(\bullet\)] In dimension \(14\), \cite{P2B-II} gives \(d_3\) or \(d_{49}\).
For powers of two, \(d_{49}\) is impossible since \(o_7(2)=3\), and
\(d_3\) holds exactly for odd exponents. In dimension \(18\) with
\(q\) odd one first separates characteristics three and seven.
In the remaining characteristics the two extra cases of Section~2.4
require a prime field and a cubic field, respectively. Here the
criterion concerns the simple quotient.

\item[\(\bullet\)] For odd \(q\) in dimension \(17\), \cite{P2B-I} distinguishes
the two cases \(d_{17}\) and \(\neg d_{17}\). In the first, when
\(r\in\{2,4\}\), one also needs \(2f=o_{17}(p)\). In the second one
uses the nine residues modulo \(42\) in Section~2.4, including \(19\)
and \(31\). For odd \(q\) in dimensions \(19,23,31\), the cases of
nontrivial centre give \(d_{19},d_{23},d_{31}\), respectively.
For trivial centre the three tests in order are
\[
 d_3\lor d_7,\qquad r\in\{0,1,6\},\qquad d_3\lor r\notin\{2,4\}.
\]
Taking the respective unions gives the three stated criteria.

\item[\(\bullet\)] All three dimensions in \cite{P2B-III} work over every odd
field. Dimension \(21\) also admits a strict pair over every even
field. For even \(q\) in dimension \(20\) there are strict pairs when
\(f\) is odd, and lifts with central value of order five when
\(f\equiv2\pmod4\). The union gives \(4\nmid f\). In dimension \(22\)
over an even field the criterion is that \(f\) be odd.

\item[\(\bullet\)] By \cite{P2B-IV} the condition in dimension \(24\) over even
fields is \(3\mid f\). For odd fields failure in that dimension
means \(q\bmod84\in\{9,25,37,81\}\), equivalently
\(q\equiv1\pmod4\) and \(q\bmod21\in\{4,9,16,18\}\).
This gives the stated positive condition. In dimension \(25\) over
odd fields one needs \(d_5\) or
\(q\bmod21\notin\{3,4,9,12,16,18\}\). For the odd fields in
dimensions \(26\)--\(38\) other than \(31\), Theorem~S applies
directly.

\item[\(\bullet\)] For even \(q\), Theorem~S covers every exponent in dimensions
\(27,28,29,33,\ldots,37\), multiples of three in dimensions \(25,31\),
and odd exponents and multiples of six in dimensions \(26,30,32,38\).
The last condition is also equivalent to being odd or divisible by
three. Lifts with central value of order five in \cite{P2B-IV} add
\(f\equiv2,10\pmod{12}\) in dimensions \(25,30\). Thus the test in
dimension \(25\) is \(3\mid f\) or \(f\equiv2\pmod4\), and in
dimension \(30\) only \(f\equiv4,8\pmod{12}\) are excluded. For the
negative directions we use the exclusions for all central values in
\cite{P2B-IV}.
\end{itemize}

\smallskip\noindent\textit{Dimensions \(19\) and \(23\) in characteristic two.}\enspace
The joint theorem of \cite{P3} states that the matrix groups and the
simple quotients are Hurwitz exactly when \(f\equiv3\pmod6\). In
the positive cases the same strict pair and its image suffice.
This corrects the exclusion in \cite[Theorem~1.3 and the last row
of Table~2]{VZ} for these dimensions. To see the role of the centre,
observe that \(o_{19}(2)=18\) since \(2^9\equiv-1\) and
\(2^6\equiv7\pmod{19}\), while \(2^{11}-1=23\cdot89\) gives
\(o_{23}(2)=11\). In dimension \(19\) the centre therefore has
order \(19\) precisely when \(f\equiv9\pmod{18}\). In dimension
\(23\) it is always trivial. For all the parameters to be excluded
the centre is trivial, so the inequalities on the natural module, its
endomorphism space and its exterior square in \cite{P3} apply directly.

Suppose now that \(f\equiv3\pmod6\). In dimension \(19\) the
construction factors out an eight-dimensional radical from a sum of
three nine-dimensional spaces and recovers the full matrix field
from the resulting pair. In dimension \(23\) one counts simultaneous
conjugacy classes under the full unitary group. The number \(N(q)\)
of absolutely irreducible classes with the prescribed spectra satisfies
\[
                         q^8/4<N(q)<4q^8.
\]
By the subfield result of \cite{P3}, any pair counted by \(N(q)\)
that generates a proper subgroup is conjugate under the full unitary
group to a pair obtained
by scalar extension from parameter \(2^j\), where
\(j\mid f,\ 3\mid j,\ j<f\). Since \(f/j\) is odd the involution
restricts correctly. Since \(3\mid j\), the smaller matrix field
contains all third and seventh roots of unity, so the spectra are
unchanged. Each class over the smaller field contributes at most one
class over the larger field. For each \(j\) it thus suffices to
subtract \(N(2^j)\). Every proper divisor of the odd integer \(f\)
is at most \(f/3\), whence the total subtraction is less than
\[
                  4\sum_{1\leq j\leq f/3} 2^{8j}
                  <5q^{8/3}<q^8/4\qquad(q\geq8).
\]
Even allowing multiple subtractions leaves a generating class.
In particular both dimensions work at \(q=8\).

Dimension \(19\) at \(q=512\) illustrates the two separate tests
one must make on a given pair. Section~3 gives two generating pairs
with normalized values \(u=1\) and \(u=\beta^{14}\ne1\).
For a third pair, extend scalars on the strict pair for \(q=8\).
Raising to the \(512\)-th power on \(\mathbb F_{64}\) agrees with
raising to the eighth power. The pair therefore remains unitary and
absolutely irreducible, with orders \(2,3,7\). Yet the group generated
is still \(\mathrm{SU}_{19}(8)\), whose order has \(2\)-part
\(2^{3\cdot171}\), compared with \(2^{9\cdot171}\) for
\(\mathrm{SU}_{19}(512)\). The centre has odd order, so the images
also generate a proper subgroup. A test for a nonidentity central
value cannot detect this subfield obstruction.

\subsection{The symplectic groups}\label{cl:symplectic}

Write \(n=2k\). In characteristic two the symplectic group has
trivial centre. Over an odd field a pair in the simple quotient
satisfying the triangle relations has a unique lift with
\(Y^3=(XY)^7=I\). Fix the sign of \(Y\) first and then that of \(X\).
We have \(X^2=\varepsilon I\), with \(\varepsilon=\pm1\).
For a generating pair with \(\varepsilon=-1\) the orders of the
lifts and their product are \(4,3,7\), and the formula of Section~3
gives \(u=-I\). For the simple group we take the union over both signs.

\smallskip\noindent\textit{Dimensions \(4\) through \(24\).}\enspace
The low-dimensional theorem and the exclusions for \(X^2=I\) in
\cite{P4A} give the symplectic rows of Section~2.5, with the
nonsimple group \(\mathrm{Sp}_4(2)\) omitted. To see how the two signs
enter in odd characteristic, take \(n=18\). The case \(X^2=I\) is
excluded by \cite{P4A} and \cite[Theorem~1.4]{VZ}. If \(X^2=-I\),
the two reciprocal eigenvalues of \(X\) each have multiplicity nine.
Thus \(X\) has fixed space of dimension \(81\) on the exterior square
of the natural module.

Suppose \(q\not\equiv0,\pm1\pmod7\). Frobenius acts transitively
on the three inverse pairs of nonidentity seventh roots. Their
multiplicities agree within each pair by the form, so all six have
the same multiplicity \(h\). The contribution of \(XY\) on the
exterior square is therefore
\(\binom{18-6h}{2}+3h^2\geq27\).
In characteristic three the Jordan blocks of \(Y\) on the exterior
square have length at most three, giving at least \(153/3=51\) fixed
dimensions. In other characteristics, if the two nontrivial cube
roots each have multiplicity \(b\) on the natural module, this
contribution is \(\binom{18-2b}{2}+b^2\geq51\).
The total is at least \(81+51+27=159\), exceeding
\(\binom{18}{2}+2=155\), the bound from Scott's inequality
(see Section~\ref{cl:scott}). Indeed the natural symplectic module
is absolutely irreducible. For any nonzero vector, differences with
its transvection images give every direction over the ground field
that is not perpendicular to it, and these span. Schur's lemma thus
bounds the fixed dimensions for the whole group on the exterior
square and its dual by one each. This rules out the other sign as well
in the stated range.

For even \(q\), the criterion in dimensions \(18\) and \(24\) is
\(3\mid f\), equivalently \(\mathbb F_8\subseteq\mathbb F_q\).
The low-dimensional theorem also covers every field in dimensions
\(14,20,22\).

\smallskip\noindent\textit{Dimensions \(26\) through \(628\).}\enspace
There are \(314-13+1=302\) even dimensions to cover. We use the
joining construction, the finite-range theorem and the even-field
theorem of \cite{P4A}. For each field parity first take the \(47\)
members of \(I\) from Section~\ref{cl:common} in the interval
\(13\leq k\leq314\), the twelve supplementary indices of \cite{P4A}
and \(k=286\), giving \(60\) indices. The dimension lists of
\cite{P4A} give the following counts after removal of previously
covered dimensions.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Argument & Even \(q\)&Odd \(q\)\\
\midrule
Strict generation at the preceding indices&60&60\\
Finite-range theorem, first two groups&156&153\\
Finite-range theorem, third group&2&1\\
Finite-range theorem, fourth group&5&44\\
Additional cases of the even-field theorem&79&0\\
\midrule
Total&302&258\\
\bottomrule
\end{tabular}
\end{center}
The remaining dimensions for odd \(q\) in \cite{P4A} are precisely
those listed below. The first three rows partition the first table
of \cite[Theorem~B]{P4B-I}. They use, in order, two words and Jordan
chains of length two, integral graphs and blocks, and transversality
on a quotient together with supplementary constructions.
\begin{center}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{94mm}@{}}
\toprule
Fields & Dimensions\\
\midrule
All odd & \(26,40,52,62,64,68,76,78,80,82,92,\)
          \(94,96,106,108,110,122,124,136,138,152,166\)\\
All odd & \(28,42,44,48,50,56,70,84,86,100,112,144,150,180\)\\
All odd & \(54,66\)\\
Split by field & \(30,32,34,36,38,46\)\\
\bottomrule
\end{tabular}
\end{center}

Dimension \(26\) illustrates the passage from a condition on \(q\) to
one on \(p\). First take all powers of three, all fields with
\(q\equiv1\pmod4\), all powers of seven, and all \(q\in S\), where
\(S\) denotes the prime powers congruent to \(\pm1\) modulo seven.
Every remaining \(q\) has \(p\equiv3\pmod4\) and \(f\) odd.
Since \(\mathbb F_7^\times/\{\pm1\}\) has order three, the exact
remainder is
\[
 p>7,\qquad p\bmod28\in\{3,11,19,23\},\qquad \gcd(f,6)=1.
\]
This is the range treated by the conjugate six-dimensional
constituents in \cite{P4B-I}.

For the third row, \cite[Theorem~R]{P4B-II} gives a construction
that adds fourteen dimensions while retaining earlier parameters
when its hypotheses hold, in particular \(q\in S\). Let \(U(q)\)
be the size of the union of the proper subfields of \(\mathbb F_q\),
taken to be zero for a prime field. For the first step in dimension
\(54\) the field-size condition is \(q>51531+8U(q)\). The
supplementary arguments of \cite{P4B-I} handle the smaller fields
and the other actions on the roots. Only the specific steps of
Theorem~R enter this argument. Existence of a pair in one dimension
by itself would give no such progression.

\smallskip\noindent\textit{The six dimensions requiring complementary arguments.}\enspace
Put \(P_j=2^{2^j}\). Let \(\mathcal C\) be the set of odd prime
powers \(q\) with \(p>P_{72}\) for which there exist
\(t\in\mathbb F_q\) and \(\lambda\in\mathbb F_q^\times\) satisfying
\[
          t^3+t^2-2t-1=0,\qquad \lambda+\lambda^{-1}=t^2-1 .
\]
Write \(\mathcal D=\{q\in\mathcal C:-7\in(\mathbb F_q^\times)^2\}\).
The roots of the cubic are the sums of primitive seventh roots
and their inverses. If such a sum is rational over the field,
Frobenius preserves the corresponding unordered pair, so
\(\mathcal D\subseteq\mathcal C\subseteq S\). In testing membership
in \(\mathcal C\), failure of the second equation for one choice of
\(t\) does not exclude the field.

The next table partitions the odd prime powers in each row. The
middle column uses the second table of \cite[Theorem~B]{P4B-I}, and
the last uses \cite[Theorem~C]{P4C}. For compactness write
\[
 \begin{gathered}
 T_7=\{7^{2j}:j\geq1\},\quad L=\{13,71\},\quad
 L'=L\cup\{113\},\quad L''=L\cup\{97\},\\
 W=\{q:p>P_{72},\ q\in S\}.
 \end{gathered}
\]
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
\(n\)&Construction&Counting\\
\midrule
\(30\)&\(p\in L\) or \(q\in\mathcal D\cup T_7\)&
\(p\notin L,\ q\notin\mathcal D\cup T_7\)\\
\(32\)&\(p\in L\) or \(q\in\mathcal D\)&\(p\notin L,\ q\notin\mathcal D\)\\
\(34,46\)&\(p\in L'\) or \(q\in W\)&\(p\notin L',\ q\notin W\)\\
\(36\)&\(p\in L''\) or \(q\in\mathcal C\) or \(p>P_{125}\)&
\(p\notin L'',\ q\notin\mathcal C,\ p\leq P_{125}\)\\
\(38\)&\(q\in S\)&\(q\notin S\)\\
\bottomrule
\end{tabular}
\end{center}
Each condition on the characteristic alone includes every positive
exponent. The two tests in each row are complementary. For instance,
in dimension \(38\) every power of seven is in the last column.
In dimension \(46\), the fields of orders \(7\) and \(49\) are
treated directly by the flag recursion and the larger powers of
seven by a uniform estimate. Theorem~C gives a positive lower bound
after removing reducible solutions, subfield cases and all other
proper images. The resulting pair generates the matrix group with
orders \(4,3,7\). Theorem~B of \cite{P4B-I} gives generation of
the matrix group by a pair satisfying \(Y^3=(XY)^7=I\) and permits
either \(X^2=I\) or \(X^2=-I\). Both constructions give orders
\(2,3,7\) in the simple quotient. This accounts for all
\(22+14+2+6=44\) remaining dimensions over odd fields. Together
with Section~\ref{cl:common} from dimension \(630\), it proves
sufficiency for the symplectic family.

\subsection{The orthogonal groups}\label{cl:orthogonal}

For a nondegenerate quadratic form \(Q\) in even dimension \(2k\),
plus and minus type mean Witt index \(k\) and \(k-1\), respectively.
In each of the three families below, the positive results give
strict pairs in the natural derived group, and the images generate
the simple quotient with the orders unchanged. The negative results
exclude the parameters in the full central quotient. No assertion
about strict pairs in spin groups is needed.

\smallskip\noindent\textit{Odd dimension over odd fields.}\enspace
The odd-dimensional criterion of \cite{P5B} gives the entries of
Section~2.5 for \(7\leq n\leq23\), including the unrestricted
dimensions \(15,19,21\). In dimension \(25\), for \(p\ne7\) the
construction for small dimensions first treats \(q=3,5,9\) and
then \(q\geq11\). A separate argument covers all powers of seven.
The low-dimensional return theorem of \cite{P5B} gives
\(27,29,\ldots,55\), with a separate sum-zero module for the powers
of three in dimension \(31\). Here the starting module is a direct
sum of dimensions \(14\) and \(19\). Taking the perpendicular space
to a common singular line and dividing by that line gives dimension
\(14+19-2=31\). The intermediate-range theorem gives
\(57,59,\ldots,663\), using a separate construction for powers of
three in dimension \(59\). Together these account for
\(1+15+304=320\) odd dimensions. Section~\ref{cl:common} and
\cite{P5A} apply for all odd \(n\geq665\).

\smallskip\noindent\textit{Small even dimensions of both types.}\enspace
The criteria of \cite{P5C-I,P5C-II} treat plus type in odd and
even characteristic, respectively, and \cite{P5B} treats minus type.
For \(8\leq n\leq24\) the two criteria agree over every even field.
Over odd fields they differ only in dimension \(12\), where plus
type works without restriction and minus type requires
\(q\bmod7\in\{0,1,6\}\). Even when the criteria agree, generation
is proved separately for the two groups. For example, in dimension
\(16\) over odd fields with \(q\in S\), the two-line lemma in
\cite{P5B} covers all minus-type cases. For plus type we use it
only for \(q=27\) or \(q\geq71\). The four remaining odd field
orders in \(S\), namely \(13,29,41,43\), have their own plus-type
construction in \cite{P5C-I}.

\smallskip\noindent\textit{The consecutive even dimensions of plus type.}\enspace
There are twenty even dimensions from \(26\) to \(64\).
For odd fields \cite{P5C-I} treats \(26,28,32\) and then uses the
short principal space construction for \(30\) and all even
dimensions from \(34\) to \(64\). For \(q=2^f\), \cite{P5C-II}
gives the following division. Only dimension \(50\) requires a
further split by the parity of \(f\).
\begin{center}
\begin{tabular}{@{}p{68mm}p{72mm}@{}}
\toprule
Construction & Dimensions\\
\midrule
Fixed space of the element of order seven and small dimensions&
\(26,28,30,32,34,38,44\)\\
Two marked vectors and propagation&
\(36,40,42,46,52\), and \(50\) for odd \(f\)\\
Cancellation in seven blocks and a pair of roots in the principal space&
\(48\), all even dimensions from \(54\) to \(64\), and \(50\) for even \(f\)\\
\bottomrule
\end{tabular}
\end{center}
We now apply \cite[Theorem~\(\mathrm D^+.8\)]{P5A}. For
\(33\leq k\leq370\) there are \(93\) indices in \(I\).
The supplementary constructions in its complement account for
\[
 21+27+29+61=138,\qquad 33+24+7+10+12+9+9=104
\]
indices, and \(k=33,34,35\) are treated separately.
This gives \(93+138+104+3=338=370-33+1\) distinct indices.
Since every \(k\geq371\) is in \(I\), this covers all even
dimensions from \(66\) onwards.

\smallskip\noindent\textit{The consecutive even dimensions of minus type.}\enspace
There are thirty even dimensions from \(26\) to \(84\). We use
the low-dimensional return theorem of \cite{P5B} for odd fields and
its theorem on minus type in characteristic two for even fields.
In the latter the Arf invariant on the nondegenerate quotient
determines the type. The polar form alone would not distinguish it.
The intermediate-range theorem of the same paper gives both field
parities for the \(150\) even dimensions from \(86\) to \(384\).
The two ranges account for \(2\cdot30+2\cdot150=360\) combinations
of dimension and field parity.

It remains to start at dimension \(386\), or half-dimension
\(k=193\). In odd characteristic the high-dimensional theorem for
minus type in \cite{P5A} allows
\[
 k=158+28a+57j+32c+21t,\qquad a,j,c,t\in\mathbb Z_{\geq0}.
\]
With \([i,j]_{\mathbb Z}\) denoting an integer interval, take the
union of the following six sets of increments.
\[
\begin{array}{lll}
 32[0,5]_{\mathbb Z},&57+32[0,4]_{\mathbb Z},&114+32[0,2]_{\mathbb Z},\\
 \{171\},&28+32[0,3]_{\mathbb Z},&56+32[0,1]_{\mathbb Z}.
\end{array}
\]
The \(21\) increments have distinct residues modulo \(21\). Let
\(b_i\) be the increment congruent to \(i\). The largest
increment is \(185\), so the progressions starting at \(158+b_i\)
with step \(21\) miss no half-dimension above \(158+185-21=322\).

In characteristic two the same theorem gives starting points
\(c_s\equiv s\pmod{42}\), listed in index order below.
\[
{\setlength{\arraycolsep}{2.7pt}\begin{array}{c|rrrrrrrrrrrrrr}
s&\multicolumn{14}{c}{c_s\text{ in increasing order of the index}}\\
\hline
0\text{--}13&126&169&170&255&214&299&342&175&134&219&220&263&306&307\\
14\text{--}27&182&183&142&227&270&271&314&189&106&191&234&235&278&363\\
28\text{--}41&112&197&198&199&242&327&328&203&162&163&206&291&250&335
\end{array}}
\]
Adding a principal block increases \(k\) by \(42\) and preserves
minus type. Since the largest starting point is \(363\), the
progressions suffice from \(363-42+1=322\) onwards.

To bring the two results down to the common starting point, define
the following sets within \(193\leq k\leq322\).
\[
 A=\{k:k-158\geq b_{(k-158)\bmod21}\},
 \qquad B=\{k:k\geq c_{k\bmod42}\}.
\]
Testing the two inequalities in each residue class gives
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Half-dimension& \(A\cap B\)& \(B\setminus A\)& \(A\setminus B\)& Neither\\
\midrule
\(193\)--\(265\)&15&30&11&17\\
\(266\)--\(322\)&36&14&7&0\\
\bottomrule
\end{tabular}
\end{center}
For the \(44\) members of \(B\setminus A\) we take the supplementary
odd-field construction of \cite{P5A}. For the \(18\) members of
\(A\setminus B\) we use its supplementary construction in
characteristic two. The two-port joining construction there covers
every even field for the remaining seventeen half-dimensions. For
odd fields the same seventeen are covered as indicated below.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Half-dimensions & Odd fields\\
\midrule
\(229,237,258,265\)&All odd characteristics directly\\
\(202,209,213,216,223,230,244,251\)&General case and a supplement for \(p=17\)\\
\(193,194,195,201,208\)&General case and a supplement for \(p=19\)\\
\bottomrule
\end{tabular}
\end{center}
Each supplement includes every positive exponent. Thus \(k\geq193\)
is covered in both characteristics. This proves the classical
criteria of Section~2 and the sufficiency assertion of Theorem~B.

\subsection{Fixed spaces for the six exclusions}\label{cl:scott}

We prove the sharpness assertion of Theorem~B directly. For the
linear, unitary, symplectic and odd-dimensional orthogonal examples
compare \cite[pp.~22--24, Theorem~1.3, Tables~1 and~2,
Theorems~1.4(4) and~1.7(2)]{VZ}. Our argument is independent of
the other entries in those tables.

\begin{lemma}[Scott's inequality]\label{cl:lemma-scott}
Let \(xyz=1\) and \(G=\langle x,y\rangle\). For a finite-dimensional
\(G\)-module \(M\) over any field write \(d_M(g)=\dim\ker(g-I\mid M)\).
Then
\[
 d_M(x)+d_M(y)+d_M(z)
 \ \leq\ \dim M+\dim M^G+\dim(M^*)^G .
\]
\end{lemma}

\begin{proof}
See \cite[p.~491]{Scott} and \cite[Theorem~2.1]{VZ}. We include
the argument to make clear that complete reducibility is unnecessary.
Let \(D_g=(g-I)M\) and form the map
\[
 D_x\oplus D_y\oplus D_z\longrightarrow M,\qquad
 (a,b,c)\longmapsto a+xb+xyc .
\]
Testing the summands successively shows that a functional
annihilates the image exactly when it is fixed by \(x,y,z\).
The map thus has rank \(\dim M-\dim(M^*)^G\). The kernel contains
all triples \(((x-I)m,(y-I)m,(z-I)m)\), since their images are
\((xyz-I)m=0\). They span a space of dimension \(\dim M-\dim M^G\).
Now use \(\dim D_g=\dim M-d_M(g)\) and rank-nullity.
\end{proof}

\smallskip\noindent\textit{The natural modules.}\enspace
In each of the six examples write \(V\) for the natural module
extended to an algebraic closure in the defining characteristic.
We first prove irreducibility and determine the invariant bilinear
forms required below.

For \(\mathrm{SL}_{31}(3)\) and \(\mathrm{SU}_{38}(4)\) the argument
of Section~\ref{cl:small} proves irreducibility. Neither module
is self-dual. In the linear case the group contains the diagonal
matrices changing two signs at a time. Invariance under these forces
all off-diagonal entries of a bilinear form to vanish. Applying the
elementary operation \(e_i\mapsto e_i+e_j\) to the pair
\((e_i,e_j)\) then kills the \(j\)-th diagonal entry. In the
unitary case scale one coordinate by a fifth root of order five,
compensating on a spare coordinate by its inverse. For two different
coordinates choose a third for the compensation. For a repeated
coordinate use the fact that the square of the fifth root is still
nontrivial. This kills every entry. We are testing bilinear forms
here, so the invariant Hermitian form causes no exception.

For \(\mathrm{Sp}_{24}(2),\Omega_{23}(3),\Omega^\pm_{24}(2)\) let
\(B\) be the symplectic form or the polar form of the quadratic form.
In all four cases \(B\) is nondegenerate. Take a Witt basis with two
mutually dual sets of vectors. Let \(h(T)\) act on their spans by
\(T,T^{-\mathsf T}\), respectively, and trivially on the orthogonal
complement, with \(T\) running through the special linear group of
the appropriate degree. In the orthogonal cases these matrices
belong to the derived group since the embedded special linear group
is perfect. Indeed, for distinct \(i,j,k\) we have
\[
 [I+aE_{ij},I+E_{jk}]=I+aE_{ik},
\]
and elementary matrices generate the special linear group.

In the image of the group algebra the product
\[
       \bigl(h(I+E_{ij})-I\bigr)\bigl(h(I+E_{jk})-I\bigr)
\]
has first block \(E_{ik}\), second block \(E_{ji}E_{kj}=0\), and
zero elsewhere. Multiplying by the corresponding element with
\(i,k\) interchanged gives a projection onto one coordinate.
The full isometry group normalizes the matrix group under
consideration. Conjugating this projection and using Witt's extension
theorem, we therefore obtain all maps
\[
                  v\longmapsto B(v,w)a,\qquad B(a,w)=1,
\]
with \(a,w\) defined over the original field and, in the orthogonal
cases, both singular.

For fixed nonzero \(w\) as above the admissible \(a\) span the
natural space. In the symplectic case differences in the affine
hyperplane \(B(a,w)=1\) give \(w^\perp\), and one further point
of the hyperplane suffices. In the orthogonal case choose a
hyperbolic pair \(a_0,w\). For \(b\in\langle a_0,w\rangle^\perp\)
the vectors
\[
                   a(b)=a_0+b-Q(b)w
\]
satisfy both requirements, and
\[
           a(b+c)-a(b)-a(c)+a(0)=-B(b,c)w .
\]
The perpendicular space is nondegenerate of dimension at least two.
We thus obtain first \(w\) and then the entire perpendicular space.
This also shows that the singular vectors over the original field
span. Given any nonzero \(v\) after scalar extension, choose \(w\)
over the original field with \(B(v,w)\ne0\), singular when required.
The images of \(v\) under our projections span \(V\). This proves
absolute irreducibility.

Now the centres consist of scalars. For our linear and unitary
groups, \(\gcd(31,2)=\gcd(38,5)=1\). Over \(\mathbb F_2\)
the only invertible scalar is the identity, and in odd dimension
over \(\mathbb F_3\) the determinant condition excludes \(-I\).
All six groups thus coincide with their central quotients. If one
of them is Hurwitz we may work directly on \(V\) with a generating
triple \(x,y,z\) of orders \(2,3,7\) with \(xyz=1\).

\smallskip\noindent\textit{Bounds on the auxiliary modules.}\enspace
The bound in Lemma~\ref{cl:lemma-scott} is \(n\) on \(V\).
On \(\operatorname{End}V\) under conjugation it is \(n^2+2\) by
Schur's lemma and the trace pairing. The map
\(v\wedge w\mapsto v\otimes w-w\otimes v\) is injective even in
characteristic two, and
\((\bigwedge^2 V)^*\cong\bigwedge^2(V^*)\).
By Schur's lemma the fixed space in \(V\otimes V\) has dimension
at most one, and zero if \(V\) is not self-dual. The same holds for
the dual tensor square. Consequently the exterior square has bound
\(\binom n2\) in the unitary example and at most \(\binom n2+2\)
in the three examples over \(\mathbb F_2\). In the linear example
over \(\mathbb F_3\) the symmetric square is also a submodule of the
tensor square, with no fixed vectors in it or its dual. Its bound
is \(\binom{n+1}2\).

\subsection{Two counterexamples over the field of three elements}
\label{cl:three}

\smallskip\noindent\textit{The linear group.}\enspace
Let \(G=\mathrm{SL}_{31}(3)\) and \(M=S^2 V\).
If the eigenspaces of \(x\) have dimensions \(s,31-s\), then
\[
 d_M(x)=\binom{s+1}2+\binom{32-s}2\geq256.
\]
The Jordan blocks of \(y\) have lengths at most three. Write
\(a\geq b\geq c\geq0\) for the column lengths of the partition,
with zeros appended as necessary, so \(a+b+c=31\). A unipotent
block is similar to its dual. Thus the fixed dimension on the tensor
product of two blocks of lengths \(i,j\) is the dimension of the
intertwining space, namely \(\min(i,j)\). Summing over ordered
pairs gives \(a^2+b^2+c^2\).

The symmetric square of one block of length \(1,2,3\) has fixed
dimension \(1,1,2\), respectively. For length two use a shear, and
for length three use the permutation matrix of a three-cycle.
Each pair of distinct blocks occurs just once in the symmetric
square. On a single block, twice its contribution to the symmetric
square less its contribution to the tensor square is \(1,0,1\),
respectively. The block multiplicities are \(a-b,b-c,c\), so
\[
 \begin{aligned}
  2d_M(y)&=a^2+b^2+c^2+(a-b)+c\\
          &=a^2+(b-1)^2+c^2+30.
 \end{aligned}
\]
The integers \(a,b-1,c\) have sum \(30\), with \(a>b-1\). Their
sum of squares is at least \(3\cdot10^2+2\). Hence \(d_M(y)\geq166\).
Since \(o_7(3)=6\), the six nonidentity seventh roots have equal
multiplicity \(h\). Pairing inverse roots gives
\[
                 d_M(z)=\binom{32-6h}2+3h^2\geq76
                  \qquad(0\leq h\leq5).
\]
The sum is at least \(256+166+76=498>496=\dim M\), contradicting
Lemma~\ref{cl:lemma-scott}.

\smallskip\noindent\textit{The odd-dimensional orthogonal group.}\enspace
Let \(G=\Omega_{23}(3)\). The block length bound gives
\(d_V(y)\geq8\). The six nonidentity seventh roots again have
equal multiplicity, giving \(d_V(z)\geq5\). Applying
Lemma~\ref{cl:lemma-scott} on \(V\) yields \(d_V(x)\leq10\).
The negative eigenspace has dimension at least \(13\) and, since
\(\det x=1\), this dimension is even, hence at least \(14\).

On \(\operatorname{End}V\) the fixed dimension is the dimension of
the centralizer algebra. For semisimple elements this is the sum of
the squares of the eigenvalue multiplicities. For unipotent elements
the preceding intertwiner calculation gives the sum of the squares
of the column lengths. Three columns of total length \(23\) minimize
this sum at \(8,8,7\). For \(z\) the expression \((23-6h)^2+6h^2\)
is least at \(h=3\) in the allowed range \(0\leq h\leq3\).
The sum of fixed dimensions is therefore at least
\[
 (14^2+9^2)+(8^2+8^2+7^2)+(5^2+6\cdot3^2)
 =533>23^2+2,
\]
again a contradiction.

\subsection{Four counterexamples in characteristic two}\label{cl:two}

For the four remaining groups we apply Lemma~\ref{cl:lemma-scott}
simultaneously to \(V\) and \(M=\bigwedge^2V\). The groups are
\(\mathrm{SU}_{38}(4)\), \(\mathrm{Sp}_{24}(2)\), \(\Omega^+_{24}(2)\)
and \(\Omega^-_{24}(2)\). Let \(a\) count the length-two
Jordan blocks of \(x\), and set \(b=d_V(y)\), \(c=d_V(z)\).
Since \(d_V(x)=n-a\), we have
\[
                          b+c\leq a\leq n/2.
\]
Each length-two block can be written as a transposition. On the
exterior square basis, \(x\) then permutes two-element subsets.
A fixed subset consists of both ends of one transposition or two
fixed points. All remaining subsets are interchanged in pairs.
Counting orbits gives
\[
 \begin{aligned}
 d_M(x)&=\tfrac12\left(\binom n2+a+\binom{n-2a}2\right)\\
       &=\frac{n^2}4+\left(\frac n2-a\right)
          \left(\frac n2-a-1\right)\geq\frac{n^2}4 .
 \end{aligned}
\]

For \(\mathrm{SU}_{38}(4)\), multiplicities are invariant under
\(\lambda\mapsto\lambda^{-4}\) by the unitary condition.
The orders of \(-4\) modulo three and seven are two and six,
respectively. Thus the two nontrivial cube roots have equal
multiplicity, as do the six nontrivial seventh roots. For the three
groups over \(\mathbb F_2\), the squaring map from the field of
definition and inversion from the form act transitively together
on each of these sets. Hence \(2\mid n-b\), \(6\mid n-c\), and
pairing inverse roots yields
\[
 d_M(y)=\binom b2+\frac{(n-b)^2}{4},\qquad
 d_M(z)=\binom c2+\frac{(n-c)^2}{12}.
\]
These convex quadratics must be minimized on the indicated
congruence classes subject to the joint constraint \(b+c\leq n/2\).

\smallskip\noindent\textit{Dimension \(38\).}\enspace
The order-three term is at least \(235\). The order-seven term is
\(103\) at \(c=8\) and at least \(109\) elsewhere. The separate
minima would give only \(361+235+103=699\), insufficient for a
contradiction. But \(c=8\) implies \(b\leq11\), hence \(b\leq10\)
by parity, making the order-three term at least \(241\). We obtain
\[
 d_M(x)+d_M(y)+d_M(z)
 \geq361+\min\{235+109,241+103\}
 =705>\binom{38}2=703.
\]

\smallskip\noindent\textit{Dimension \(24\).}\enspace
The order-three term is at least \(92\). The order-seven term is
\(42\) at \(c=6\) and at least \(48\) elsewhere. At \(c=6\) we have
\(b\leq6\), giving at least \(96\) for the order-three term. Thus
\[
 d_M(x)+d_M(y)+d_M(z)
 \geq144+\min\{92+48,96+42\}
 =282>\binom{24}2+2=278.
\]
This contradiction applies separately to the symplectic group and
to each of the two orthogonal groups.

Each counterexample is in the last admissible dimension before the
corresponding bound, proving minimality in all six cases. If we
include odd-dimensional orthogonal groups over even fields, the
isomorphism
\(\mathrm P\Omega_{2k+1}(q)\cong\mathrm{PSp}_{2k}(q)\) of Section~3
shows that dimension \(25\) still fails over \(\mathbb F_2\), while
all odd dimensions from \(27\) onwards work over fields of either parity.
This completes the proof of Theorem~B.

\section{The five exceptional series}\label{sec:exceptional}

We prove Theorem~\ref{thm:exceptional}. Write \(q=p^f\), with \(p\) prime and \(f\geq 1\).
Throughout this section \(G\) is the finite simple group in question and
\(S\) is the group of rational points of the corresponding simply connected
algebraic group. Put \(P=XY\). A \emph{strict generating pair} consists of
\(X,Y\in S\) generating \(S\), with
\[
                (|X|,|Y|,|P|)=(2,3,7).
\]
These orders survive in \(G\), since otherwise \(G\) would be cyclic.
In the opposite direction one has to examine the central powers of the
lifts, as in Section~\ref{sec:lifts}. This matters in particular for split \(E_6\) in
characteristic seven and for \(E_7\) in odd characteristic.

\medskip
\noindent\textbf{Fixed spaces and compression.}
For a module \(V\) write \(d_V(g)=\dim V^g\).
Scott's inequality \cite{Scott}, applied to \(X,Y,P^{-1}\) with
\(H=\langle X,Y\rangle\), gives
\[
 d_V(X)+d_V(Y)+d_V(P)
       \leq \dim V+\dim V^H+\dim (V^*)^H.
\]
In particular, if the target group has no fixed vectors on \(V\) or its
dual, a sum exceeding \(\dim V\) rules out generation.

To prove absolute irreducibility of a candidate pair, we shall repeatedly
use a smaller space. Suppose \(P^7=1\) and put
\[
                J=1+P+\cdots+P^6,\qquad U=JV .
\]
Use column vectors for the following argument. For a nondegenerate
invariant symmetric form \(B\), the operator \(J\) is self-adjoint and
\(\ker J=U^\perp\). Suppose that the \(H\)-translates of \(U\) span \(V\)
and that, for a specified set of words \(w\) in the generators, the
operators \(Jw|_U\) act irreducibly together over the algebraic closure.
Work over this closure. A nonzero submodule \(W\) cannot have \(JW=0\),
since then \(W\) would be orthogonal to every translate of \(U\).
Consequently \(W\cap U\ne0\). This intersection is invariant under all
the compressed operators, so it contains \(U\), whence \(W=V\).

A second test uses the kernel of a single compression. The formula
\[
                \overline B(Jx,Jy)=B(x,Jy)
\]
defines a nondegenerate symmetric form on \(U\), by the description of
\(\ker J\). If \(A\) is a self-adjoint element of the image of the group
algebra, then \(JA|_U\) is self-adjoint for \(\overline B\), since
\(B(AJx,Jy)=B(Jx,AJy)\). Suppose its kernel is a line spanned by
\(b_0\), and the orbit of \(b_0\) spans \(V\). For any proper submodule
\(D\) over the algebraic closure, \(b_0\notin D\), so the compression
is injective and hence invertible on \(JD\subseteq D\). Thus
\(\overline B(b_0,JD)=0\), or equivalently \(B(b_0,D)=0\).
Cyclicity of \(b_0\) forces \(D=0\). Both tests apply in characteristic
seven, where \(J=(P-1)^6\) and \(J^2=0\).

Absolute irreducibility still leaves possible proper subgroups. In the
tests below, all ranks, traces and word orders required to exclude them
must hold for the \emph{same pair}.

\subsection{The groups of type \texorpdfstring{\(F_4\)}{F4}}\label{sec:exc-F4}

The main theorem of \cite{P6} gives
\[
       F_4(q)\text{ is Hurwitz}\quad\Longleftrightarrow\quad
       p\ne 2\ \text{or}\ 3\mid f .
\]
Here the central kernel is trivial. Pierro \cite[Theorem~5]{Pi2}
established the positive cases \(q=3,5,7,8\).

\medskip
\noindent\textbf{Characteristic two.}
In the \(52\)-dimensional adjoint module the fixed dimensions are at
least \(28,16,8\), respectively \cite[Lemma~6]{Pi2}. Neither this
module nor its dual has a nonzero vector fixed by the whole group,
as verified on root elements in \cite{P6}. The bounds sum to \(52\),
so Scott's inequality forces equality in all three for a generating
pair. The remaining class
of elements of order seven is \(7\mathrm{O}\), which requires
\(q\equiv\pm1\pmod 7\). Since \(2\) has order three modulo seven, this
amounts to \(3\mid f\).

Write \(q=8^k\). The construction in \cite{P6} uses a specific pair over
\(\mathbb F_8\) as a point of deformation. Over \(\mathbb F_{64}\) two
words have orders \(16777217\) and \(16773121\), divisible by \(97\) and
\(433\), respectively. No maximal subgroup has order divisible by both
primes \cite[Tables~1 and~8]{Cr}. For \(3\leq k\leq32\), the individual
constructions verify absolute irreducibility on the two \(26\)-dimensional
factors of the adjoint module. The traces of the same word on both
factors exclude subfield subgroups and Ree subgroups.

For the remaining fields we use the smooth point over \(\mathbb F_8\)
of \cite{P6}. In affine nine-space, the relation \(P^7=1\) has local
codimension at most eight there. If \(P_0\) denotes the product at
that point, the entries of
\[
 (P^3-P^{-4})P_0^4=(P^7-I)P^{-4}P_0^4
\]
have degree at most eight. The rank calculation in \cite[Section~2]{P6}
gives eight independent differentials for this system as well, since the last factor \(P^{-4}P_0^4\) specializes to the identity
there. They cut out a smooth curve
at the given point. Imposing the remaining equations leaves local
dimension at least one, so they vanish on the whole component through
the point. Uniqueness gives descent to \(\mathbb F_8\). The degree is at
most \(D=8^8\), and a word trace has nonzero differential on the tangent
line. With \(r=\sqrt q\), the point estimate on the normalization, after
all exclusions in the generation test, is bounded below by
\[
             r^2+1-(2^{48}+96D)r-(2^{18}+1)D .
\]
This is positive at \(r=2^{49}\) and increasing thereafter, so it
suffices for \(k\geq33\). Each field gets its own parameter. Extending
scalars on the original pair would leave its image in the group over
\(\mathbb F_8\).

\medskip
\noindent\textbf{Odd characteristic.}
For \(q=11\) two words in \cite{P6} have orders \(14521,14642\).
The divisors \(1117,7321\) give multiplicative orders \(12,8\) for
\(11\), respectively. Together they exclude every maximal subgroup
by \cite[Tables~1 and~7]{Cr}. The remaining cases with \(p\geq5\) use
the six-dimensional anti-symplectic involution of \cite[Lemma~F]{P6}.
The parameter curve is
\[
 \begin{aligned}
 s^2&=128g(t),\\
 g(t)&=729t^6-2430t^5+3159t^4-2160t^3+999t^2-330t+41 .
 \end{aligned}
\]
Where the construction is defined, the three power relations hold
identically, and for \(W=XYXY^2\) the trace in dimension \(27\) is
\[
                   \operatorname{tr}_{27}(W)=9t^2+3+\frac4{3(t-1)} .
\]
The test in \cite{P6} requires this trace to generate \(\mathbb F_q\)
over \(\mathbb F_p\). The matrix \((X-I)J(X-I)\) must have rank two,
the translates of its row space must span a space of dimension \(26\),
and the associated two-dimensional compressions must span the full
matrix algebra of dimension four. Also \(W^i\ne1\) for
\(i=8,12,13,18,21,28\). In characteristic seven the characteristic
polynomials of \(W,W^2\) must have greatest common divisor of degree
three. These conditions together exclude all proper images. A sufficient
inequality for finding one point satisfying them all is
\[
         q+1>30+16\sqrt q+2\bigl(36896+264627\,\mathbf 1_{p=7}\bigr).
\]
It holds for \(q>10^5\) if \(p\ne7\), and for \(q>10^6\) if \(p=7\).
Below these bounds, after the prime fields already covered, \cite{P6}
treats \(9587\) prime fields beginning with \(13\) and \(86\) nonprime
fields individually. The second count follows by taking the powers
starting at \(p^2\) up to the respective bounds for \(p\geq5\).
For \(p=7\) the exponents are two through seven.

In characteristic three the change of basis used in dimension six fails
on reduction. The change-of-lattice argument in \cite{P6} first takes
a totally ramified extension, preserving the residue field, and transfers
the integral word traces to the standard lattice. On the
\(25\)-dimensional middle subquotient of this lattice,
\(D=(X-I)J(X-I)\) has rank at most one and \(D\) is zero on both
trivial outer factors. For two lists of \(25\) words each, the matrix
\[
                   (\operatorname{tr}_{27}(D U_i V_j))_{i,j=1}^{25}
\]
is nonsingular. Writing the resulting rank-one operator as \(b\lambda\)
gives entries \((\lambda U_i)(V_j b)\), by additivity of trace along
the invariant flag. Thus both lists span on their respective sides,
and the \(V_jDU_i\) span the entire endomorphism algebra. This test uses traces, which transfer between lattices
even though the ranks of the reductions can change. One also checks
that the trace of \(W\) generates the field and that
\(\operatorname{tr}_{27}(W^i)\ne0\) for the six exponents above.
The uniform parameter choice works for \(f\geq14\). The individual checks
for \(2\leq f\leq13\)
and the case \(q=3\) complete the proof for \(F_4\).

\subsection{Generation in the two forms of \texorpdfstring{\(E_6\)}{E6}}\label{sec:exc-E6positive}

Let \(\varepsilon=1\) in the split case and \(-1\) in the twisted case,
and write \(G=E_6^\varepsilon(q)\). Then
\[
           G=S/Z(S),\qquad |Z(S)|=\gcd(3,q-\varepsilon).
\]
For \(q>2\) and \(p\ne7\) the constructions in \cite{P7} give strict
generating pairs in both forms. We explain separately how one obtains
the required rational structures.

\medskip
\noindent\textbf{Powers of two.}
In the split group over \(\mathbb F_4\), two words have orders
\(241,4161\) in \(S\) and \(241,1387\) in \(G\). The prime divisors
\(241,19\) in the quotient together exclude all maximal subgroups
\cite[Tables~2 and~9]{Cr}. For the \(177\) fields with \(3\leq f\leq179\)
the tests on the adjoint module check spanning on both sides,
compression and generation of the field by traces. For \(f\geq180\),
one cuts out a curve through a pair over \(\mathbb F_2\) that generates
a proper subgroup. With \(D=12^{12}\), the smooth branch construction
of \cite{P7} bounds the number of usable points from below by
\[
              q+1-(D^2+104D)\sqrt q-(1+2^{22})D>0 .
\]
The adjoint trace detects proper subfields even for subgroups involving
a graph automorphism, since this automorphism too acts by a change of
basis on the adjoint module.

In the twisted case take \(T^q=T+1\) in the quadratic extension and
put \(d=T^2+T\in\mathbb F_q\). There are \(q\) choices of \(T\).
The pair is fixed by the composite of the graph and field automorphisms.
Using twelve rows and columns of \(J\) on the adjoint module, the
two spanning tests each give dimension \(78\), and the compressed
algebra has dimension \(12^2\). A trace on the \(27\)-dimensional
module is \((1+d)/d^2\). The subfield test of \cite{P7} for the
twisted group requires only subgroups of the same type over subfields
of odd prime index. Such a subfield has size \(2^j\) with \(j\mid f\)
and \(j\leq f/3\). Each trace value rules out at most four parameters,
by solving first a quadratic in \(d\), then \(T^2+T=d\).
For \(f\geq16\) the number passing all tests is at least
\[
                       q-39600-4f\,2^{f/3}>0 .
\]
There are individual constructions for \(2\leq f\leq15\).

\medskip
\noindent\textbf{Powers of three and five.}
In characteristic three the adjoint module is factored by its centre,
giving a module of dimension \(77\). In characteristic five one uses the
whole adjoint module. The table gives the ranges for the strict pairs in
\cite{P7}. The case of split \(E_6(3)\) was already known by
\cite[Lemma~37]{Pi2}. Deformation requires checking the particular
initial pair as well.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Form & \(p\) & Individual exponents \(f\) & Uniform construction\\
\midrule
Split   & \(3\) & \(1\)--\(17\) & \(f\geq18\), Laurent polynomials\\
Split   & \(5\) & \(1\)--\(14\) & \(f\geq15\), curve of degree \(\leq192\)\\
Twisted & \(3\) & \(1\)--\(15\) & \(f\geq16\), biquadratic cover\\
Twisted & \(5\) & \(1\)--\(10\) & \(f\geq11\), curve of genus one\\
\bottomrule
\end{tabular}
\end{center}
For example, the lower bound \(q-1-296071776-16f\sqrt q\) in the
split case in characteristic three is \(85680008\) at \(f=18\).
Each loss as a fraction of \(q\) decreases thereafter. In the split
case in characteristic five the degree bound comes from intersecting
six quadrics and a cubic. Each remaining matrix equation has degree
at most eight and vanishes on the smooth branch to order at least
\(1700>8\cdot192\). The intersection bound forces it to vanish
identically on the component.

\medskip
\noindent\textbf{Characteristic at least eleven.}
Both forms use the six-dimensional construction of \cite[Lemma~F]{P6}.
For clarity, write \(J_0=\left(\begin{smallmatrix}0&I_3\\-I_3&0\end{smallmatrix}\right)\).
On the three summands of the minimal module, the involution of
\cite{P7} takes the form
\[
 X(M)=\operatorname{diag}
 \bigl(-M,M,-\Lambda^2(J_0^{-1}M^{\mathsf T}J_0)\bigr),
\]
where each eigenspace of the six-dimensional involution \(M\) has
dimension three. The initial \(M\) in \cite{P7} is the negative of
the one used in \cite{P6}. Negation leaves the exterior square
unchanged. To justify this model, \cite{P7} checks the action of
thirty root groups, including the exterior square of the dual action
on the last summand, and both cross terms in the change of basis.
For the two forms of \(E_6\) the seventh power relation holds on the
common quartic of \cite{P7}, written here as
\[
                 t^2=387420489s^4-699560064s^2+258707456 .
\]
In the twisted case the coordinates must satisfy \(s^q=-s,\ t^q=t\).
A single application of Lang's theorem descends
both elements simultaneously. The two forms share a geometric curve,
but the twisted form requires this descent and its own exclusion of
proper subgroups.

On the normalization one excludes poles and other forbidden points,
failures of the recognition test and points giving proper subfields.
In characteristic \(1289\) one first normalizes at the double root.
Allowing for at most \(108\) points lost to the twisted change of basis,
a common lower bound is
\[
              q+1-22-31800-108-10\sqrt q>0
                       \qquad(q\geq34000).
\]
Below this bound there are \(3634\) prime fields and \(38,7,2\) fields
of degrees two, three and four, respectively, since \(11^5>34000\).
For each of these \(3681\) fields the two forms have separately
verified pairs. This completes the positive cases.

\subsection{Central lifts and flags in characteristic seven}\label{sec:exc-E6flags}

Let \(q=7^f\). Pierro \cite[Lemmas~11--14]{Pi2} excluded strict
generation in both forms and obtained \(3\mid f\) as a necessary
condition for the split simple group. Theorem~A of \cite{P8} excludes
the remaining split groups \(E_6(343^m)\). We give the argument linking
the canonical lifts to that count.

\medskip
\noindent\textbf{Spectra of canonical lifts.}
Suppose that \(a,b\) form a Hurwitz generating pair of \(G\).
Take the unique order-preserving lifts \(X,P\) of \(a,ab\), respectively,
and set \(Y=X^{-1}P\). Thus
\[
                 X^2=P^7=1,\qquad Y^3=\beta\in Z(S).
\]
In the notation of Corollary~\ref{cor:lift}, \(u=\beta^{14}=\beta^{-1}\).
Here \(\beta\) denotes the central cube called \(u\) in \cite{P8}.
By Proposition~\ref{prop:lift}, \(\langle X,Y\rangle=S\).
Let \(L,M\) be the adjoint and minimal modules of dimensions \(78,27\).
Both are absolutely irreducible for \(S\).
By \cite[Tables~3 and~4]{Pi2} and the class calculation of
\cite[Lemma~1]{P8}, the fixed dimensions satisfy the following restrictions. We list
the two dimensions for an involution together.
\[
 \begin{aligned}
 (d_L(X),d_M(X))&\in\{(38,15),(46,11)\},\\
 d_L(Y)&\in
   \begin{cases}
     \{24,30,36\},&\beta=1,\\
     \{28,46\},&\beta\ne1.
   \end{cases}
 \end{aligned}
\]
The unipotent blocks of \(P\) have length at most seven, so
\(d_L(P)\geq12,\ d_M(P)\geq4\).
As \(46+24+12>78\), Scott's bound first forces \(d_L(X)=38\).
If \(\beta=1\), the inequality \(38+30+12>78\) forces \(d_L(Y)=24\).
In that class all three eigenvalues on \(M\) have multiplicity nine.
Hence
\[
      d_M(X)+d_M(Y)+d_M(P)\geq15+9+4=28>27 ,
\]
a contradiction. This excludes the twisted group, since
\(\gcd(3,q+1)=1\).

In the split case the centre has order three. If \(\beta\ne1\), then
\(|Y|=9\), and Scott's bound on \(L\) is attained with fixed dimensions
\(38,28,12\). The product belongs to the geometric unipotent class
\(E_6(a_3)\). On \(M\), the three cube roots of \(\beta\) occur with
multiplicities \(7,10,10\). The eigenvalue of multiplicity seven is
defined over \(\mathbb F_q\), so \(9\mid 7^f-1\), or \(3\mid f\).
Replacing \(Y\) by \(Y^{-1}\) exchanges the two nontrivial central
cubes while preserving the generated group and the order of the product,
since \(XY^{-1}=XP^{-1}X\). Fix one such cube and write \(q=343^m\).

The three choices of which eigenvalue has multiplicity seven give a
single projective class for the second element taken alone. For the
ordered pair the lifts \(X,P\) are uniquely determined, so one cannot
multiply \(Y\) independently by a central element. Geometric conjugation
in the adjoint group lifts to conjugation in the simply connected group
and preserves this spectrum of \(Y\). We therefore have three distinct
possibilities for simultaneous conjugacy.

\medskip
\noindent\textbf{Geometric orbits with flags.}
Put \(k=\overline{\mathbb F}_7\). Let \(\mathbf D\) be the adjoint
algebraic group over \(k\), with split \(q\)-power Frobenius \(F\).
The group of inner-diagonal automorphisms \(D=\mathbf D^F\) has order
\(3|G|\). Denote the two projective semisimple classes above by
\(\mathcal X,\mathcal Y\), in order. Choose the standard parabolic
\(\mathbf Q=\mathbf L_0\mathbf U\) with Levi simple roots \(2,3,5\)
in the Bourbaki numbering, of semisimple type \(A_1^3\). Put
\[
 \begin{aligned}
 \mathcal T&=\{(a,b,g\mathbf Q)\mid a\in\mathcal X,\ b\in\mathcal Y,\
                              ab\in g\mathbf U g^{-1}\},\\
 \Omega&=\mathbf D(k)\backslash\mathcal T(k).
 \end{aligned}
\]
We need a compatible flag only over \(k\).

Two structural facts from \cite{P8} are essential. First, every element
of \(\mathbf U\) has seventh power one, and each element of class
\(E_6(a_3)\) has a finite nonempty set of compatible flags. Indeed,
\(\dim\mathbf L_0=12\) and \(\dim\mathbf U=33\). Thus the map
\[
 \mathbf D\times^{\mathbf Q}\mathbf U\longrightarrow\mathbf D,
                  \qquad [g,v]\longmapsto gvg^{-1}
\]
has irreducible source of dimension \(66\). The construction in the
\(A_1A_5\) subsystem in \cite{P8} puts a representative of \(E_6(a_3)\)
in the image. Its adjoint fixed space has dimension twelve, giving
class dimension at least \(66\). Hence the class is dense in the
image, every element of the image has seventh power one, and the
fibres over this class all have dimension zero.

Second, the maximal subgroup analysis and subfield descent in \cite{P8}
show that every pair occurring in \(\mathcal T\) has product in
\(E_6(a_3)\) and no common fixed vector on \(L\). This includes pairs
generating proper subgroups. The three class dimensions sum to
\(40+50+66=156\). The centralizers are smooth, in the unipotent case
because the centralizer and its Lie algebra both have dimension twelve.
At \(g_1g_2g_3=1\), right translation to the identity identifies the
image of the differential of multiplication on the three classes with
\[
   \sum_{i=1}^3\operatorname{Ad}(g_1\cdots g_{i-1})
                        (1-\operatorname{Ad}(g_i))L .
\]
Its orthogonal complement for the nondegenerate Killing form is the
common fixed space. Thus the differential is surjective, and the fibre
over one has local dimension \(156-78=78\). The joint stabilizer has
zero Lie algebra, so the orbit too has dimension \(78\). These orbits
are open in the fibre and there can be only finitely many of them in a
variety of finite type. Adding the finitely many flags for each pair
shows that \(\Omega\) is finite.

\medskip
\noindent\textbf{Which orbits does a rational count detect?}
Let \(F_0\) denote the \(343\)-power Frobenius, so \(F=F_0^m\).
By Lang's theorem \cite{La}, an \(F\)-stable geometric orbit has a
rational base point. If \(A\) is its finite stabilizer, the rational
orbits inside it are parametrized by the \(F\)-twisted conjugacy classes
of \(A\). Their total number of points divided by \(|D|\) is
\[
 \sum_{[c]_F\subseteq A}\frac{1}{|C_A(cF)|}
     =\sum_{[c]_F\subseteq A}\frac{|[c]_F|}{|A|}=1.
\]
All other geometric orbits contribute zero. Consequently
\[
           N(q):=\frac{|\mathcal T^F|}{|D|}
                 =|\operatorname{Fix}(F_0^m\mid\Omega)|.
\]
If \(h\) is the order of the permutation induced by \(F_0\) on
\(\Omega\), then \(N(q)=|\Omega|\) whenever \(h\mid m\). This allows
flags defined only over extensions and several rational orbits within
a geometric orbit.

\medskip
\noindent\textbf{The \(7\)-adic constant term.}
Let \(x,y\) be rational representatives of the semisimple classes and
put \(L_0=\mathbf L_0^F,\ U_0=\mathbf U^F\). Each of these geometric
classes gives one \(D\)-class. Fixing the flag, apply the Frobenius class
multiplication formula for each product \(v\in U_0\). There are
\(|D|/(|L_0||U_0|)\) flags and
\(\sum_{v\in U_0}\chi(v^{-1})=|U_0|\dim V_\chi^{U_0}\), where
\(V_\chi\) affords \(\chi\). Hence
\[
 N(q)=\frac{|D|}{|C_D(x)|\,|C_D(y)|\,|L_0|}
     \sum_{\chi\in\operatorname{Irr}(D)}
             \frac{\chi(x)\chi(y)\dim V_\chi^{U_0}}{\chi(1)} .
\]
The \(7\)-part of the prefactor is \(q^{36-16-11-3}=q^6\).
Normalize the valuation by \(v_7(7)=1\). The character calculation of
\cite{P8} leaves the following contributions modulo terms of valuation
at least \(v_7(q)\).
\begin{enumerate}
\item At each of the three central parameters in the dual group, two
Weyl characters contribute \(1,3\). The total is \(3(1+3)=12\).
\item For the linear parameters of a Levi of type \(D_5\) in the
dual group, take \(j=0,\ldots,q-2\). Let \(\zeta\) be the nontrivial
complex cube root corresponding to \(\beta\). Omit \(0,(q-1)/3\)
and \(2(q-1)/3\), where the centralizer is larger. Since \(9\mid q-1\),
all three omitted phases equal one. The three flag orbits of lowest
degree contribute \(3(\sum_{j=0}^{q-2}\zeta^j-3)=-9\).
\item For the remaining term of dual type \(A_1A_5\), the common
reflection subgroup has order \(36\) and the intersection of stabilizers
has order \(72\). The two cosets have equal signed coefficients in degree
six, with phase ratio \((-1)^q=-1\). They contribute zero in total.
\end{enumerate}
Thus \(v_7(N(343^m)-3)\geq3m\). Taking \(m=hj\) gives
\[
                  v_7(|\Omega|-3)\geq3hj\qquad(j\geq1),
\]
which forces \(|\Omega|=3\).

The subsystem example of \cite{P8} is defined over \(\mathbb F_{343}\).
Applying the seventh-power Frobenius gives the other two positions of
the eigenvalue of multiplicity seven. All three pairs preserve a
decomposition of the minimal module
\[
                M=\Lambda^2 V_6\oplus(V_2\otimes V_6^*),
                  \qquad 27=15+12 .
\]
They are pairwise nonconjugate and each admits a compatible flag, so
they exhaust the three orbits. Any generating pair would still act
irreducibly after scalar extension. Adding a flag would give a fourth
orbit, a contradiction. This excludes split \(E_6\) in characteristic
seven.

\subsection{The two forms of \texorpdfstring{\(E_6\)}{E6} over the field of two elements}\label{sec:exc-E6binary}

Pierro \cite[Theorem~1]{Pi1} excluded the split group \(E_6(2)\).
For \(G={}^2E_6(2)\) we use the fixed-product count of \cite{P7}.
The margin in this count is small. After two families of proper images
have been counted, there is still room for exactly one generating orbit.

\medskip
\noindent\textbf{The size of a generating orbit.}
For \(z\) fixed, let \(n_z\) count the ordered pairs
\(x\in a^G,\ y\in b^G\) with \(xy=z\). Define their mass by
\(m=n_z/|C_G(z)|\). Equivalently one counts all pairs with product
in \(z^G\) and divides by \(|G|\). The ordinary character table gives
\[
 n_z=\frac{|G|}{|C_G(a)|\,|C_G(b)|}
       \sum_{\chi\in\operatorname{Irr}(G)}
         \frac{\chi(a)\chi(b)\chi(z^{-1})}{\chi(1)} .
\]
There are three classes each of elements of orders two and three,
and two of elements of order seven. Of the eighteen combinations,
eleven give zero. The remaining seven are as follows \cite{P7}.
\begin{center}
\begin{tabular}{@{}cccrr@{}}
\toprule
\(x\) & \(y\) & \(xy\) & \(n_z\) & \(m\)\\
\midrule
\(2\mathrm A\)&\(3\mathrm A\)&\(7\mathrm A\)&\(7\)&\(1/20160\)\\
\(2\mathrm B\)&\(3\mathrm A\)&\(7\mathrm A\)&\(294\)&\(1/480\)\\
\(2\mathrm B\)&\(3\mathrm B\)&\(7\mathrm B\)&\(315\)&\(15/56\)\\
\(2\mathrm C\)&\(3\mathrm A\)&\(7\mathrm A\)&\(6615\)&\(3/64\)\\
\(2\mathrm C\)&\(3\mathrm B\)&\(7\mathrm B\)&\(6321\)&\(43/8\)\\
\(2\mathrm C\)&\(3\mathrm C\)&\(7\mathrm A\)&\(517440\)&\(11/3\)\\
\(2\mathrm C\)&\(3\mathrm C\)&\(7\mathrm B\)&\(128968\)&\(329/3\)\\
\bottomrule
\end{tabular}
\end{center}
Within each order the centralizer orders distinguish the classes, so
\(A=\operatorname{Aut}(G)\) preserves each class. As \(|A:G|=6\)
\cite{Wi}, every pair with trivial pointwise stabilizer in \(A\) has
an \(A\)-orbit of mass six. This applies to any generating pair, leaving
only the last row. Fix \(z\in 7\mathrm B\). By transitivity on the
product class, the pairs in such an orbit with product \(z\) form a
single free orbit under the stabilizer \(A_z\), of size
\[
                   |A_z|=6|C_G(z)|=6\cdot1176=7056.
\]
We exhibit three disjoint collections of pairs in the last row
generating proper subgroups.

\medskip
\noindent\textbf{Twelve orbits from a Fischer subgroup.}
In one copy of \(\mathrm{Fi}_{22}<G\), the construction in \cite{P7}
uses its permutation action of degree \(3510\) to obtain twelve pairs.
Nine generate \(\mathrm{Fi}_{22}\) and three generate subgroups of
order \(1092\). The orders of three fixed words give twelve distinct
triples, so the pairs remain inequivalent under \(A\).

Each image contains an element of order thirteen, which is
self-centralizing in \(G\) \cite{Wi}. Thus the pointwise stabilizer
in \(G\) is trivial, since otherwise the image would be cyclic.
A nontrivial stabilizer in \(A\) would give an outer automorphism of
order two or three fixing the image pointwise. Among the fixed groups
in \cite{Wi}, the only ones with order divisible by thirteen are
\(F_4(2)\) and \({}^3D_4(2){:}3\), both of order prime to eleven.
This disposes of the nine images containing an element of order
eleven. In the other three cases, the maximal subgroups of \(F_4(2)\)
with orders divisible by both seven and thirteen are of type
\({}^3D_4(2){:}3\). Perfectness would put the image in \({}^3D_4(2)\),
which has no maximal subgroup of order divisible by \(1092\)
\cite{P7}. Hence all twelve pointwise stabilizers in \(A\) are trivial.
The twelve orbits belong to the last row and account for
\(12\cdot7056=84672\) pairs with product \(z\).

\medskip
\noindent\textbf{Copies of \(\mathrm{SL}_2(8)\) with a marked involution.}
Put \(U=\mathrm{PSU}_6(2)\). Mark a pair by an involution
\(t\in2\mathrm A\) centralizing it. By the local structure in \cite{Wi}
and the complement argument in \cite{P7},
\[
 C_G(t)=Q\rtimes U,\qquad |Q|=2^{21},\qquad
 V=Q/\langle t\rangle\simeq\mathbb F_2^{20}.
\]
Embed \(L=\mathrm{SL}_2(8)\) in \(U\) by taking the absolute trace of
the determinant pairing on \(\mathbb F_8^2\), then extending scalars
to \(\mathbb F_4\) and using the same Gram matrix for the Hermitian
form. The centralizer in \(U\) is trivial \cite{P7}, so
\(|N_U(L)|\leq|\operatorname{Aut}(L)|=3\cdot504\).

Subgroups of \(V\rtimes L\) projecting isomorphically onto \(L\)
are graphs of cocycles \(d\), with \(d(gs)=d(g)+g\,d(s)\).
After extending scalars, \(V\) is the third exterior power of the
six-dimensional module. The calculation in \cite{P7} expresses all
values of \(d\) along a spanning tree of the Cayley graph in terms of
the values at three generators, then imposes all \(504\cdot3\) edge
relations. Their rank on the sixty unknowns is \(34\), and \(V^L=0\).
Consequently there are \(2^{26}\) graphs. Counting cohomology classes
would lose a factor of \(2^{20}\), the size of the group of coboundaries.

The inverse image of each graph in \(C_G(t)\) is a central extension
of \(L\) by \(\langle t\rangle\). In a Sylow two-subgroup the square
of a lift defines a function of degree at most two on the quotient
\(\mathbb F_2^3\), with values in \(\langle t\rangle\simeq\mathbb F_2\).
A multiplier of order seven makes the function constant away from zero.
Every monomial of degree at most two sums to zero over \(\mathbb F_2^3\).
Since the value at zero is zero, the common value must also be zero.
Thus this Sylow subgroup is elementary abelian. Induce a linear
character taking \(t\) to \(-1\) from it to the inverse image of the
graph. The induced representation has odd degree \(63\), and its
determinant takes \(t\) to \(-1\). The determinant has image of order
two by perfectness of \(L\), so its kernel is a complement. Perfectness
also gives uniqueness of that complement \(H\).

From \(C_U(L)=1\) and \(V^L=0\) we have
\(C_{C_G(t)}(H)=\langle t\rangle\). By the class fusion and count
in \cite{P7}, each \(H\) has \(1512\) ordered pairs of the required
orders, all generating \(H\) and belonging to the last row. For given
\(t\), the pair determines \(H\), its graph and its projection.
Allowing all marks and just the chosen \(U\)-class of projections, the
marked mass is at least
\[
 \frac{|G|}{2^{21}|U|}
 \frac{|U|}{3\cdot504}\,
 2^{26}\frac{1512}{|G|}=32.
\]

\medskip
\noindent\textbf{Removing duplicate marks.}
Choose a base mark \(t\) for each pair admitting a mark. A different
mark \(t'\) cannot commute with \(t\), by the centralizer calculation.
Now
\[
 C_G(z)=\langle z\rangle\times\mathrm L_3(2),\qquad
 C_G(H)\cap\langle z\rangle=1 .
\]
Thus \(C_G(H)\) embeds in \(\mathrm L_3(2)\). If \(tt'\) had order
four, its square would be a second involution in \(C_G(H)\) commuting
with \(t\). If it had order seven, \(t\) would invert it, whereas the
normalizer of a subgroup of order seven in \(\mathrm L_3(2)\) has
order \(21\). The possible element orders leave only order three.
Since \(tt'\) commutes with \(z\), the power map gives \(tt'\in3\mathrm A\).
For each fixed pair the map \(t'\mapsto tt'\) is injective. Keeping
the pair as well gives an injection from all excess copies to triples
\((x,y,tt')\).

To count these triples in reverse, fix \(a\in3\mathrm A\).
As \(C_G(a)=\langle a\rangle\times U\), the perfect group \(H\)
lies in the second factor. The element \(y\) has a cube root of order
nine in \(H\), hence in this copy of \(U\). The power map in \(U\)
therefore puts \(y\) in its class \(3\mathrm b\). For this class and the
unique order-seven class of \(U\), class multiplication gives masses
\(0,0,1\) for the three involution classes respectively \cite{P7}.
Thus there are \(|U|\) such pairs in total.
The excess mass is at most
\[
                   \frac{|G|}{3|U|}\frac{|U|}{|G|}=\frac13 .
\]
Thus the images of order \(504\) contribute at least
\(1176(32-1/3)=37240\) distinct pairs with product \(z\).

\medskip
\noindent\textbf{Seven more pairs.}
The bound now stands at \(128968-84672-37240=7056\).
In the \(27\)-dimensional representation of the triple cover over
\(\mathbb F_4\), another pair in \cite{P7} generates a subgroup of
order \(504\) containing the three scalars. Its image in \(G\)
therefore has order \(168\), distinct from the preceding image orders.
The first two classes are those of the last row. The unique lift of
order seven of the product fixes a space of dimension three, as for
a known representative of \(7\mathrm B\). The other class fixes a
space of dimension nine. Conjugate the product to \(z\), then conjugate
the pair simultaneously by \(\langle z\rangle\). This gives seven
distinct pairs, since otherwise both elements would commute with \(z\)
and hence with one another, contrary to the order conditions.
There are at most
\[
                    128968-84672-37240-7=7049<7056
\]
possible generating pairs. This excludes the last orbit and also
rules out strict generation of every central cover of \(G\).

This conclusion contradicts the unpublished positive result attributed
to Norton by Pierro \cite[Introduction, p.~754 of the journal version]{Pi2}. We have not seen that
proof and cannot identify the source of the discrepancy. Wilson
\cite[\S14]{Wi} discusses the distribution of pairs in this row and
sampling. The three lower bounds above use his local structure results
and public character tables and representations. Their proofs in
\cite{P7} are independent of the proposed full distribution and the
sampling frequencies.

Combining this with the preceding two subsections gives, for both signs,
\[
   E_6^\varepsilon(q)\text{ is Hurwitz}
                  \quad\Longleftrightarrow\quad q>2\ \text{and}\ p\ne7 .
\]

\subsection{The simple group of type \texorpdfstring{\(E_7\)}{E7} and its double cover}\label{sec:exc-E7}

The main theorem of \cite{P9} gives pairs generating \(S\), of orders
\((2,3,7)\) in even characteristic and \((4,3,7)\) with \(X^2=-I\)
in odd characteristic. Both give orders \((2,3,7)\) in \(G\).
In the odd case \(|Z(S)|=2\), and Corollary~\ref{cor:lift} gives
\(u=(X^2)^{21}=-I\). These particular projective pairs consequently
have no strict lifts. The existence of other pairs admitting strict
lifts is a separate question.

\medskip
\noindent\textbf{Powers of two.}
The case \(q=2\) is \cite[Theorem~5]{Pi2}. For larger fields take
the \(18\)-dimensional image of \(J\) on the \(132\)-dimensional simple
quotient of the adjoint module. Seven conjugate correction terms in
\cite{P9} preserve the triangle relations because their sum and all
their pairwise products vanish. Nonzero minors for spanning on both
sides and for the compressed algebra have total degree at most
\[
                       132(22+24)+18^2\cdot112=42360 .
\]
One word trace equals the parameter. The union of the proper subfields
has size less than \(2\sqrt q\), and \(q-42360-2\sqrt q>0\) for
\(f\geq16\). Individual pairs cover exponents two through fifteen.

\medskip
\noindent\textbf{Recognition in odd characteristic.}
For a pair in \(S\) with \(X^2=-I,\ Y^3=P^7=1\), the criterion of
\cite{P9}, based on \cite[Theorem~1(ii) and Table~1.1]{LS}, requires
absolute irreducibility on the \(133\)-dimensional adjoint module.
One word trace or characteristic polynomial coefficient on the
\(56\)-dimensional or the adjoint module must generate the field.
In addition a single word \(w\) in the quotient must satisfy
\[
             w^4\ne1,\quad w^{18}\ne1,\quad w^{57}\ne1,\quad w^{63}\ne1.
\]
For \(q=5\) one must also exclude \(M_{22},\mathrm{HS},\mathrm{Ru}\).
A projective word of prime order greater than \(29\) suffices in place
of all these power and sporadic group tests. The field condition
rules out subfield groups of the same type, and the four powers
together rule out \(\mathrm{PSU}_3(8)\). In the deformations below
we test absolute irreducibility by compression on \(JL\), of dimension
\(19\) for the
adjoint module \(L\), even in characteristic seven.

\medskip
\noindent\textbf{Small characteristics.}
Separate constructions cover \(q=3,5,7,9\). For the other fields in
the table one deforms along lines keeping \(P\) fixed, hence keeping
the image of \(J\) fixed. In each case the nonzero minors and the
tests for nonidentity of powers in \cite{P9} cost at most \(b\) in
total degree. The union of the proper subfields has size at most
\[
            \sum_{1\leq j\leq f/2}p^j<\frac{p}{p-1}\sqrt q .
\]
Using the trace formula on the corresponding line, \(q>b+2\sqrt q\)
suffices to meet all conditions at once. The third column gives the
first exponent for this estimate. The last column omits the four
fields treated separately.
\begin{center}
\begin{tabular}{@{}lrrc@{}}
\toprule
Prime \(p\)&\(b\)&First uniform \(f\)&Individual \(f\)\\
\midrule
\(3\)&\(4812\)&\(8\)&\(3\)--\(7\)\\
\(5\)&\(9338\)&\(6\)&\(2\)--\(5\)\\
\(7\)&\(9338\)&\(5\)&\(2\)--\(4\)\\
\(11,13\)&\(9338\)&\(4\)&\(1\)--\(3\)\\
\(17,19\)&\(4670\)&\(3\)&\(1,2\)\\
\(23\leq p\leq67\)&\(9338\)&\(3\)&\(1,2\)\\
\bottomrule
\end{tabular}
\end{center}
For instance \(17^3-2\sqrt{17^3}>4670\), whereas the bound \(9338\)
would not reach the cubic field. The directions used in characteristics
five and seven are defined over the prime field. A direction over the
quadratic field through the earlier point over \(\mathbb F_5\) gives
only even exponents.

\medskip
\noindent\textbf{Characteristics at least seventy-one.}
The eight-dimensional construction is split when a primitive fourth
root of unity belongs to the field, and uses an inner twist otherwise.
In \cite{P9} one first chooses a point on a curve and then a parameter
on a line through that point. The sufficient inequalities for these
two choices are, respectively,
\[
 \begin{aligned}
 q-1-2\sqrt q &> 4+16138+8\cdot\frac{71}{70}\sqrt q,\\
 q &> 1498+2\cdot\frac{71}{70}\sqrt q .
 \end{aligned}
\]
Both hold at \(q=18000\) and the differences increase thereafter.
Since \(71^3>18000\), below this bound only prime and quadratic fields
remain. Enumeration gives \(1009\) split prime fields, \(1036\) prime
fields requiring the inner twist, and \(13\) quadratic fields. In each
of these \(2058\) fields the individual verification imposes all tests
on one pair. This proves that every \(E_7(q)\) is Hurwitz.

\subsection{Recognizing and constructing generating pairs in \texorpdfstring{\(E_8\)}{E8}}\label{sec:exc-E8test}

The main theorem of \cite{P10} gives a strict generating pair over
every finite field. Here the centre is trivial and the simply connected
and adjoint groups coincide. Write \(L\) for the \(248\)-dimensional
adjoint module.

\medskip
\noindent\textbf{Recognition.}
By the criterion of \cite{P10}, based on \cite[Corollary~2,
Table~1.1 and the associated starred note]{LS}, it suffices to find
a pair over the given field satisfying the triangle relations, acting
absolutely irreducibly on \(L\), and with word traces jointly generating
\(\mathbb F_q\). In characteristic three we must also rule out the
Thompson group \(\mathrm{Th}\). The traces exclude subfield groups
of the same type. For the later computations over prime fields, we
explain how to exclude the \(2\)-local subgroup
\(K=2^{5+10}.\mathrm L_5(2)\) in odd characteristic.

Suppose that \(H=\langle X,Y\rangle\) lies in \(K\). For the normal
\(2\)-subgroup \(N=2^{5+10}\) of \(K\), put
\(A=\{a\in Z(N)\mid a^2=1\}\). The nonzero weight spaces of \(A\)
on \(L\) are permuted transitively by \(H\), since each orbit sum
is a submodule. If there were only one weight then \(A\) would act by
scalars. The only invertible scalar preserving the nonzero Lie bracket
is the identity, contradicting faithfulness. Thus the permutation
action of \(K\) is nontrivial. As \(N\) centralizes \(A\), the action
factors through the simple group \(\mathrm L_5(2)\) and is faithful
on this quotient.

The number of weight spaces divides \(248=8\cdot31\). If it were
prime to \(31\), there would be at most eight spaces, too few to
admit a permutation of order \(31\). By transitivity the image of
\(H\) in \(\mathrm L_5(2)\) also has order divisible by \(31\).
Since \(2\) has order five modulo \(31\), this image is irreducible
on the natural five-dimensional binary module. But the fixed dimensions
of the images of \(X,Y,P\) there are at least \(3,1,2\), respectively.
Indeed \((X-1)^2=0\), and the nontrivial third and seventh roots of
unity have Frobenius orbits of lengths two and three. This contradicts
Scott's inequality, since \(3+1+2>5\).

\medskip
\noindent\textbf{Characteristics two and three.}
For two families defined by root group elements in \cite{P10}, one
checks that the compressions generate the full matrix algebra on
the \(38\)-dimensional space \(JL\) and that the translates span on
both the module and its dual. Over \(\mathbb F_2\) the parameter zero
works. Over larger fields of characteristic two write \(0,1\) for
the letters \(XY,XY^2\), respectively. Two traces are
\[
   a=\operatorname{tr}_L(0011)=1+t+t^2,\qquad
   b=\operatorname{tr}_L(001011)=t+t^3 .
\]
If \(t\notin\{0,1\}\), they recover \(t=1+b/(a+1)\).
In characteristic three the trace
\(\operatorname{tr}_L(XYXYY)=t^3-1\) is a bijective function of
\(t\). If an absolutely irreducible image lies in \(\mathrm{Th}\),
the latter acts absolutely irreducibly as well. There are at most
\(48\) isomorphism classes of irreducible modules and at most \(48\)
conjugacy classes of elements of \(\mathrm{Th}\), so all such
realizations together exclude at most \(48^2\) trace values.
Combining these tests with the degrees of the minors and the loss
to proper subfields gives the following lower bounds for the number
of admissible parameters.
\[
 \begin{aligned}
  q-2\sqrt q-201024 &\geq 60096 &&(q=2^f,\ f\geq18),\\
  q-2\sqrt q-332472-2304 &\geq195207 &&(q=3^f,\ f\geq12).
 \end{aligned}
\]
Individual verifications cover \(2\leq f\leq17\) in characteristic
two and \(1\leq f\leq11\) in characteristic three. For the latter
fields one word in the same pair has nonidentity power of exponent
\(\operatorname{lcm}(2^{15}|\mathrm{GL}_5(2)|,|\mathrm{Th}|)\).

\medskip
\noindent\textbf{The remaining odd fields.}
Suppose \(p\geq5\). We apply the following constructions of \cite{P10}
successively to the fields still to be treated.

\begin{enumerate}
\item If \(q\equiv1\pmod3\), take \(r^2-r+1=0\).
On a line defined by root group elements, one word has trace
\(-1+216(1+r)s^3\). For \(p\ne7\), the dimension of \(JL\) and
the rank of a self-adjoint compression on it are \(38,37\).
For \(p=7\) the corresponding numbers are \(35,34\). In both cases
the orbit of the kernel line spans \(L\), so the second compression
test at the beginning of this section proves absolute irreducibility.
At most \(119424+6\sqrt q\) and \(138720+6\sqrt q\) parameters,
respectively, are lost. This suffices from \(2^{17}\) and \(7^7\),
respectively. Reductions of integral matrices and \(51\) individual
constructions cover the smaller fields. This includes all powers of
seven.

\item We now have \(p\equiv2\pmod3\) and \(f\) odd. For
\(q\geq2^{408}\), use the curve construction of \cite[Section~4]{P10}.
At a pair given by monomial matrices one takes \(39\) root group
directions and \(38\) local equations. Differentiating words gives
an orbit of \(84\) roots. Two rounds of Lie brackets then generate
the whole adjoint module. The point estimate on the resulting curve
allows us to avoid both reducible points and proper subfields.

\item Henceforth \(q<2^{408}\). For \(p=5,11,17,23,29\), a
two-step deformation in the half-spin module has a quadratic term
cancelling the bracket in the seventh power relation. The check is
individual for \(q<2^{18}\). Above this range
\(160032+8\sqrt q<q\) suffices.

For the remaining primes \(p\equiv5\pmod{12}\), necessarily
\(p\geq41\), use exterior powers of a nine-dimensional space.
Frobenius fixes the fourth roots of unity and interchanges the
primitive cube roots. Compose Frobenius with the bracket-preserving map
\[
   (A,b,c)\longmapsto(-A^{\mathsf T},-c,-b)
\]
on \(\mathfrak{sl}_9\) and the two exterior cubes.
Both minus signs on the exchanged summands are essential.
The two generators descend simultaneously.
The norm test at two integral specializations leaves only \(41,53\)
for separate verification among the prime fields. For nontrivial
extensions of odd degree, \(q\geq41^3\) gives \(59712+4\sqrt q<q\).

\item For \(p\equiv11\pmod{12}\), four lines in the half-spin module
first cover \(47,59,71,83\). This leaves \(p\geq107\). Quadratic
reciprocity gives
\[
                    \left(\frac{-7}{p}\right)=\left(\frac p7\right).
\]
Thus \(-7\) is a square for residues \(11,23,71\) modulo \(84\) and
a nonsquare for residues \(47,59,83\). In the first three classes use
two inequivalent seven-dimensional summands. Integral norms at two
parameters cover the prime fields. For the extensions,
\(184692+8\sqrt q<q\).

\item For the last three residue classes put \(R(D)=D^4+32D^2+243\).
If \(R\) has a root in \(\mathbb F_p\), the two possible values
of its square are \(-16\pm\sqrt{13}\). Their product \(243=3^5\)
is a nonzero square since \(p\equiv-1\pmod{12}\). Thus the four roots
are distinct and rational. A second construction in dimension nine in
\cite{P10} tests three matrices at each root. If at a given parameter
at least one matrix were singular at each root, restriction of scalars
would give a total rank deficiency of at least four for the three
matrices. Their integer determinant product would then be divisible by
\(p^4\). The greatest common divisor of these products at two parameters
has no such divisor \(p^4\). Hence some single root and parameter pass
all three tests. For extensions of odd degree greater than one, use
\(80016+4\sqrt q<q\).

\item If \(R\) has no root and \(q\geq200000000\), use the half-spin
deformation of \cite{P10}. The first parameter \(t\) determines a
quadratic form. After factoring out simultaneous conjugation, the two
isotropic lines are individually rational precisely when \(-7F(t)\)
is a nonzero square, with \(F\) as in the next subsection.
The factor \(-7\) matters here. Over the quadratic extension of the
constant field the discriminant has the square class of \(F(t)\),
whereas \(F(0)=144\) and Frobenius interchanges the lines at \(t=0\).
Thus the constant factor over the ground field must be a nonsquare.
The fibre at zero serves only to determine this square class. The
construction itself must avoid auxiliary denominators and vanishing
minors, giving the further requirement \(B(t)\ne0\) below.
First choose \(t\) with \(F(t)\) a nonsquare, then the second parameter
on the resulting line. The sufficient inequalities for these two steps,
\[
       \frac{q-12-11\sqrt q}{2}>91140720,\qquad q>184692+8\sqrt q ,
\]
both hold from \(q=200000000\) onwards.
\end{enumerate}

\subsection{The last eight cubic fields and the prime fields for \texorpdfstring{\(E_8\)}{E8}}\label{sec:exc-E8finite}

It remains to treat
\[
 \begin{gathered}
 p\geq107,\qquad p\bmod84\in\{47,59,83\},\qquad
 R\text{ has no root in }\mathbb F_p,\\
 f\text{ odd},\qquad p^f<200000000.
 \end{gathered}
\]
Since \(107^5>200000000\), only \(f=1,3\) are possible.
We give the finite sieve of \cite{P10} and explain why ten sets of
integer computations suffice for most of the prime fields.

\medskip
\noindent\textbf{The primes and the cubic extensions.}
The sieve of Eratosthenes below \(200000000\) gives \(1385013\)
primes in the indicated range and residue classes. For each compute
\[
                        \gcd(R(D),D^p-D)
\]
over \(\mathbb F_p\), using repeated squaring modulo \(R\) to evaluate
\(D^p\). The second polynomial has precisely the elements of
\(\mathbb F_p\) as roots. Removing the \(346473\) primes for which
the gcd has positive degree leaves \(1038540\).

Since \(584^3<200000000<585^3\), the cubic cases come from the
surviving primes at most \(584\), namely
\[
                  131,\ 167,\ 227,\ 383,\ 419,\ 479,\ 503,\ 563 .
\]
Over each cubic field, \cite{P10} gives parameters in the field and
verifies the triangle relations, the compression relations for
\(39\) words and cyclicity. The matrices of \(J\), the chosen image
basis, the cyclic spanning columns, the first-column pairings and
the kernel test have ranks
\[
 \begin{array}{lrrrrr}
   \text{over the cubic field} &38&38&248&38&37\\
   \text{after restriction to the prime field} &114&114&744&114&111 .
 \end{array}
\]
For that same pair, the coefficient of the linear term in the power
basis expansion of the trace of \(P^2Y\) is nonzero. Thus the trace
generates the cubic field and the criterion of
Section~\ref{sec:exc-E8test} applies. The eight prime fields themselves
remain part of the following count.

\medskip
\noindent\textbf{Partition of the prime fields.}
Write \([c_0,\ldots,c_n](t)=\sum_{j=0}^n c_jt^j\). The polynomial
governing descent is
\[
 \begin{aligned}
 F(t)={}&[4,-34,16,172,681,-2088,1269](t)\\
        &{}\cdot[36,222,464,-168,-1671,-504,1701](t).
 \end{aligned}
\]
Let \(B(t)\) be the product of the following factors, with brackets
evaluated at \(t\).
{\small
\[
 \begin{gathered}
 t(t-1)(t+1)(3t-2),\qquad [-2,-3,6],\\
 [-1,-3,-3,9],\qquad[3,-1,-9,9],\\
 [-1,-2,2,14,-3,-36,27],\\
 [8,-16,-130,12,1366,1563,-5301,-4968,9153,3402,-5103],\\
 [-16,-8,608,2018,-101,-11475,-1395,24570,-14175].
 \end{gathered}
\]}
Test the following reduced fractions \(t=a/b\), \(b>0\), in order.
\[
 \begin{gathered}
 -\tfrac12,\ \tfrac12,\ -2,\ 2,\ -\tfrac13,\ \tfrac13,\ -3,\ 3,\
 -\tfrac14,\ \tfrac14,\\
 \tfrac32,\ -\tfrac58,\ \tfrac37,\ -\tfrac1{10},\ \tfrac18,\
 -\tfrac15,\ -\tfrac32 .
 \end{gathered}
\]
A prime belongs to the first group for which, in \(\mathbb F_p\),
\[
          b\ne0,\qquad B(a/b)\ne0,\qquad W^{(p-1)/2}=-1,
                         \qquad W=b^{12}F(a/b).
\]
Here \(W\) is integral, and multiplication by \(b^{12}\) does not
change the square class. The counts within each row are given in
increasing order of the group number.
\begin{center}
\small
\begin{tabular}{@{}lcl r@{}}
\toprule
Range & Groups & Counts & Total\\
\midrule
\(p\leq184692\) & \(1\)--\(17\) &
 \(\begin{array}[t]{@{}l@{}}
 780,396,209,77,47,24,15,10,3,2,\\
 0,0,1,0,0,0,0
 \end{array}\) & \(1564\)\\
\addlinespace
\(p>184692\) & \(11\)--\(17\) &
 \(544,259,124,58,26,9,1\) & \(1021\)\\
\(p>184692\) & \(1\)--\(10\) &
 \(\begin{array}[t]{@{}l@{}}
 518800,258721,129855,65016,32409,\\
 15934,8249,3960,1929,1082
 \end{array}\) & \(1035955\)\\
\bottomrule
\end{tabular}
\end{center}
In particular, a prime in the first row requires group thirteen.
The first successful fraction is unique, and the row totals add to
\(1038540\). This establishes a partition. We still have to exhibit
or prove the existence of generating pairs in each part.

\medskip
\noindent\textbf{Individual tests in \(2585\) prime fields.}
For each field in the first two rows, \cite{P10} chooses a hyperbolic
basis of the natural \(16\)-dimensional space, constructs the associated
half-spin action and verifies the power relations at the second
parameter \(s=1\). On the \(38\)-dimensional compression there is an
operator of rank \(37\). Its right and left kernels are cyclic for
the compressed algebra and its dual, respectively.

Indeed, a proper submodule over the algebraic closure cannot contain
the right kernel, so the operator is invertible on this submodule.
The left kernel therefore annihilates the submodule, as do all its
translates under the dual action. By dual cyclicity the submodule is
zero. The translates of \(JL\) span \(L\), so absolute irreducibility
follows from the first compression test of this section. This proves
generation in all \(2585\) prime fields.

\medskip
\noindent\textbf{A common geometric test for each of ten groups.}
In the last row all primes within one group use the same \(t\), but
the second parameter \(s\) will be chosen separately in each prime
field. We first prove nonvanishing at a geometric point, then descend
the parameter line and find a rational point on it.

Fix a group and take the biquadratic field
\(K=\mathbb Q(r,z)\), with \(r^2=-7\) and \(z^2=W\). The adjoint model
is the sum of the exterior square of the natural \(16\)-dimensional
module and an even half-spin module, of dimensions \(120\) and \(128\).
The construction in \cite{P10} gives a first-order direction \(v\) and
a second-order correction \(d\) such that
\[
            X_s=\exp(s\,\operatorname{ad}v+s^2\operatorname{ad}d)\,X,
                       \qquad P_s=X_sY
\]
satisfy the triangle relations. The exponential is a finite polynomial,
and the matrices of the generators, the product and their inverses have
degree at most four in \(s\). We use three determinants at the
geometric sample \(s=1\).

Put \(J_s=\sum_{j=0}^6P_s^j\) and form the matrix \(C\) from the
\(38\) specified columns of \(J_s\). Along this line \(J_s\) has
constant rank \(38\), since \(J_s/7\) is an idempotent defining a
direct summand of constant rank. Let \(B_L\) be the matrix of the
invariant symmetric form. For the \(39\) words in \cite{P10} of form
\[
      w_i=X_sP_s^{a_1}X_s\cdots P_s^{a_h}X_s,\qquad
                 0\leq h\leq4,\qquad |a_j|\in\{2,3\},
\]
put \(S_i=w_i+w_i^{-1}\) and \(F_i=C^{\mathsf T}B_L S_i C\).
The \(F_i\) are symmetric. We require the following three determinants
to be nonzero.
\begin{enumerate}
\item Form \(T\) from the first columns of \(F_1,\ldots,F_{38}\)
and take \(\det T\).
\item Take the signed maximal minors \(c_i\) of the matrix of all
\(39\) first columns, giving a relation among them. Delete the first row
and column of \(\sum_i c_iF_i\) and take its determinant of order \(37\).
\item Take the determinant of the first \(248\) columns of
\[
                    [C\mid X_s C\mid P_s X_s C\mid\cdots\mid P_s^6 X_s C].
\]
\end{enumerate}
Let \(b_0\) be the first column of \(C\). Invertibility of \(T\)
forces the columns of \(C\) to be a basis of \(J_sL\).
Since \(J_s C=7C\), pairing \(J_s S_i b_0\) with this basis gives
seven times the first column of \(F_i\). Thus the group algebra
applied to \(b_0\) contains \(J_sL\), and the third determinant makes
\(b_0\) cyclic on \(L\). The second determinant and the first-column
relation say that the self-adjoint compression
\[
                   J_s\Bigl(\sum_i c_i S_i\Bigr)\bigm|_{J_sL}
\]
has kernel precisely \(\langle b_0\rangle\). Indeed the form is
nondegenerate on \(J_sL\), as \(J_s/7\) is a self-adjoint projection.
By the kernel test at the start of this section, the pair acts
absolutely irreducibly, already over the algebraic closure.

\medskip
\noindent\textbf{What the integer tests prove.}
Let \(\Pi\) be the product of all target primes in this group.
For a denominator-cleared element
\[
              e=A+rB+zC_1+rzD_2,\qquad A,B,C_1,D_2\in\mathbb Z ,
\]
two successive quadratic norms give
\[
 \begin{aligned}
 \mathrm N_{K/\mathbb Q}(e)
    ={}&\bigl(A^2-7B^2-W(C_1^2-7D_2^2)\bigr)^2\\
       &{}+7(2AB-2WC_1D_2)^2 .
 \end{aligned}
\]
If this integer is coprime to \(\Pi\), then \(e\) remains nonzero
under every reduction in every target characteristic. In each of the
ten groups, \cite{P10} verifies coprimality with \(\Pi\) for five
quantities accounting for the denominators and minors of the model
and descent, \(\det T\), cancelled common factors, the cyclicity minor
and the kernel minor. All fifty gcds are one. Thus the geometric
tests above hold in every target characteristic.

We explain the exact reconstruction of the large determinants.
Suppose that each of the four integer coefficients of each entry of
a matrix of order \(n\) has absolute value less than \(2^h\), and
\(|W|\) has \(k\) binary digits. At each complex embedding every
entry has absolute value less than \(2^{h+\lceil k/2\rceil+4}\).
By the permutation expansion of the determinant and inversion of
the four sign evaluations, its four coefficients have absolute
values less than \(2^B\), with
\[
              B=n\bigl(h+\lceil k/2\rceil+4+\lfloor\log_2n\rfloor+1\bigr)+4.
\]
At each auxiliary odd prime both square roots exist and are nonzero.
Elimination for all four sign choices, followed by taking sums and
differences, gives the four coefficients modulo the prime.
The product of the pairwise coprime moduli used in reconstruction
exceeds \(2^{B+1}\). Each coefficient is therefore uniquely determined
by its symmetric residue.

In particular, computing the residues and reconstructing the integers
from them are separate checks. For the two large determinants per
group, the twenty lists in \cite{P10} contain \(1047439\) auxiliary
prime entries in all. After withholding the first five entries and
one middle entry of each list, the bit length of the product of the
remaining moduli exceeds \(B+2\) in each case. For example, for the
cyclicity matrix in the first group \(n=248,\ h=349,\ k=16\).
Thus \(B+2=91518\), while the product has \(95218\) bits.
The reconstructed integers match the withheld residues. These auxiliary
primes serve only for integer arithmetic.

\medskip
\noindent\textbf{Descent of the line.}
For a target prime, both \(-7\) and \(W\) are nonsquares, so Frobenius
negates \(r,z\) simultaneously. Write \(B_0\) for the first-order
directions arising from simultaneous conjugation fixing \(Y\), and
\(\sigma(r,z)=(-r,-z)\). In the ambient even half-spin space,
\cite{P10} constructs a change-of-basis intertwiner \(L_0\) and takes
four columns of \(B_0\) to form \(D_0\). Solving on five rows, then
substituting back into all \(128\) rows, gives
\[
                  L_0\sigma(v)=D_0 c+\alpha v,\qquad\alpha\ne0.
\]
No spanning assertion for the four columns of \(D_0\) is needed.

It is essential that \(v\notin B_0\). Otherwise inverse conjugation
would remove the first-order term and uniqueness would force the
second-order correction to vanish as well. The undeformed pair
preserves the \(120\)-dimensional exterior square, contrary to the
geometric absolute irreducibility just proved. Thus \(v+B_0\) spans
a nonzero Frobenius-stable line in the quotient. In a basis over the
prime field, normalize one nonzero coordinate to one. All coordinates
are then Frobenius-fixed. Solving linear equations over the prime
field gives a rational representative, and its unique correction is
rational too. Changing the representative amounts to simultaneous
conjugation, and scaling reparametrizes the line. On the descended
line there is consequently a geometric point carrying all three
nonvanishing tests at once.

\medskip
\noindent\textbf{One parameter in the prime field.}
Transport the basis and the constant test vectors by that one
conjugation. Keep them fixed from now on and vary only \(s\).
The degree of \(J_s\) is at most \(24\). Each entry of \(F_i\) has
degree at most \(2\cdot24+4(5+4\cdot3)=116\), and each column in
the cyclicity minor has degree at most \(52\). Since the \(c_i\)
are minors of order \(38\), each entry used for the second test has
degree at most \(39\cdot116\). The product of the three determinants
is a nonzero polynomial of degree at most
\[
                    38\cdot116+37\cdot39\cdot116+248\cdot52=184692.
\]
Using the actual words, \cite{P10} also gives the sharper bound
\(3656+139416+8712=151784\). The partition uses only the first bound.
All target primes in these ten groups exceed it, the smallest being
\(184859\). Even if the polynomial has coefficients in the algebraic
closure, it cannot vanish at every \(s\in\mathbb F_p\).
A single such \(s\) therefore passes all three tests. The parameter
line has already descended, so this pair belongs to the group over
\(\mathbb F_p\). If either generator or their product were trivial,
the coprime order conditions would make both generators trivial,
contradicting irreducibility. The orders are thus exact. There is no
proper subfield and the recognition criterion proves generation.

This finishes \(E_8\) over every finite field. Together with the
preceding four series it proves the criteria of Section~\ref{sec:tables} for all
five exceptional series, hence Theorem~\ref{thm:exceptional}. The isomorphism reductions
of Section~\ref{sec:lifts} and the classifications of Sections~\ref{sec:prior} and~\ref{sec:classical} now account
for all isomorphism classes of finite simple groups. This proves
Theorem~\ref{thm:main}.\hfill\(\square\)

\section{Extension towers}\label{sec:towers}
Fix the type, its rank or dimension, and the characteristic \(p\).
Call \(f\ge1\) admissible if the corresponding group over the field
of order \(p^f\) is defined and is nonabelian simple, using the
parameter conventions of Section~\ref{sec:tables}.

\begin{corollary}
In every such tower the exponents giving Hurwitz groups form the
union of a finite set and finitely many infinite arithmetic
progressions. Their natural density in the positive integers is a
computable rational number. The same holds for the relative density
among the admissible exponents when these are infinite in number.
\end{corollary}
\begin{proof}
The tests on \(f\) in the tables involve bounds, congruences and
individual exceptions. Further tests use the residue of \(p^f\)
modulo a fixed integer. These include the actual central orders
\(\gcd(n,p^f\pm1)\). Any multiplicative orders of fixed elements
needed at this stage are constants. Write a modulus as \(p^a b\),
with \(p\nmid b\). For \(f\ge a\) the residue modulo \(p^a\) is
zero, and the residue modulo \(b\) has period
\(\operatorname{ord}_b(p)\), interpreted as one for \(b=1\).
Take the least common multiple \(L\) of these periods and of the
moduli imposed directly on \(f\), including the tests of admissibility.
Beyond all isolated exceptions and endpoints, test \(L\) consecutive
exponents. If \(a_0\) are admissible and \(r_0\) give a positive
answer, the two densities are \(r_0/L\) and, for \(a_0>0\),
\(r_0/a_0\).
\end{proof}

\begin{example}
For \(\mathrm{PSL}_{15}(7^f)\) the criterion is
\(f=1\) or \(3\mid f\) or \(4\mid f\).
In a period of length twelve the two divisibility tests succeed
at four and three positions with one overlap. The isolated exponent
one has no effect on the density \(1/2\).
\end{example}
\begin{example}
Compare the two groups of degree 19 in characteristic two. For the
linear group, \(\operatorname{ord}_{19}(2)=18\). If \(3\nmid f\),
the centre is trivial and the field has type \(D_1\) or \(D_2\).
If \(3\mid f\), it has type \(D_0\) or \(D_3\) and both possible
centre orders give a positive answer. For the unitary group the
condition is \(f\equiv3\pmod6\). Both towers start giving positive
answers at \(f=3\), but their densities are \(1/3\) and \(1/6\),
respectively.
\end{example}
\begin{example}
For \(\mathrm{PSL}_2\) there is precisely one positive exponent
in every characteristic. Taking a fixed pair to a larger field
preserves all three orders but cannot enlarge the subgroup it
generates. In this example even a new choice of pair cannot give
a second positive exponent.
\end{example}

\appendix
\section{Tools for checking generation certificates}\label{sec:certificates}

Suppose that two matrices already satisfy the triangle relations. How
can one check that they generate the prescribed group? In some cases
one recovers all elementary matrices, as in the explicit example in
Section~\ref{sec:cert-eval}. In others one first proves absolute
irreducibility and then excludes the remaining proper subgroups.
Sections~\ref{sec:cert-compress}--\ref{sec:cert-field} explain how to
meet several requirements at a single parameter value. The last section
deals with the converse problem. Even several thousand unaccounted-for
solutions can be too few to allow generation.

\subsection{A transvection and a determinant over the prime field}
\label{sec:cert-eval}

\begin{lemma}[Evaluation over the prime field]\label{lem:cert-eval}
Let \(q=p^f\), \(F=\mathbb F_q\), \(n\ge2\), and
\(H\le\mathrm{SL}_n(F)\). Matrices act on column vectors on the left.
Suppose that \(H\) contains \(U=I+ab\), \(K\) and \(Z\), where \(a\)
is a nonzero column and \(b\) a nonzero row with \(ba=0\) and \(bK=b\).
Put \(m=f(n-1)\). For each \(0\le j<m\), expand the entries of
\[
 (bZK^ja,\ bZ^2K^ja,\ \ldots,\ bZ^{n-1}K^ja)
\]
in the same \(\mathbb F_p\)-basis of \(F\), producing one row of a
square matrix \(M\) of size \(m\). If \(\det M\ne0\), then
\(H=\mathrm{SL}_n(F)\).
\end{lemma}

\begin{proof}
Write \(v_j=K^ja\). Since \(bv_j=0\) and \(bK=b\),
\[
 K^jUK^{-j}=I+v_jb,\qquad (v_jb)(v_kb)=0.
\]
Multiplication thus adds the columns. In particular \(I+vb\in H\) for
every \(v\) in the \(\mathbb F_p\)-span of the \(v_j\). The prime field
appears because taking integer powers gives precisely its scalars.

Let \(B\) have rows \(b,bZ,\ldots,bZ^{n-1}\). By the determinant
hypothesis, the columns \(Bv_j\) span \(\{0\}\times F^{n-1}\) over
\(\mathbb F_p\). As \(b\ne0\), the image of \(B\) also contains a vector
with nonzero first coordinate. Hence \(B\) is invertible over \(F\),
and the \(v_j\) span \(\ker b\) over \(\mathbb F_p\). Conjugating
\(I+vb\) by \(Z^{-i}\) on the left and \(Z^i\) on the right now gives
every matrix of the form
\[
 I+w bZ^i,\qquad bZ^iw=0,\quad 0\le i<n.
\]
In the coordinates given by \(B\), the functional \(bZ^i\) reads the
\((i+1)\)-st coordinate. Thus \(BHB^{-1}\) contains all elementary
matrices \(I+cE_{k\ell}\), where \(k\ne\ell\) and \(c\in F\).
Row additions reduce any determinant-one matrix to a diagonal matrix.
The remaining diagonal factor is a product of matrices supported on two
coordinates with diagonal entries \(t,t^{-1}\). On those coordinates,
\[
 \begin{aligned}
 W(t)&=(I+tE_{12})(I-t^{-1}E_{21})(I+tE_{12}),\\
 W(t)W(-1)&=\operatorname{diag}(t,t^{-1})\qquad (t\ne0).
 \end{aligned}
\]
This proves the claim.
\end{proof}

\emph{Example.}
The following pair proves Hurwitz generation of both
\(\mathrm{SL}_{16}(13)\) and \(\mathrm{PSL}_{16}(13)\).
Read the rows of \(X\) on the left and those of \(Y\) on the right.
Each character gives one entry, with \(\mathtt{A},\mathtt{B},\mathtt{C}\)
denoting \(10,11,12\), respectively.
\begin{center}
\begin{minipage}{.56\linewidth}
\begin{verbatim}
C0000003C7860000    3000000000000000
0C000004058A0000    0300000000000000
00C0000603000000    0030000000000000
000C00002000A000    0003000000000000
0000C00C51453861    0000300000000000
00000C0A76297937    0000030000000000
000000C29085B0C1    0000003000000000
0000000310000000    509465B100000000
00000005A0000000    8C71181010000000
00000009B1000000    C940CB1001000000
00000007A0100000    510B261000100000
0000000630010000    341BBCB000010000
0000000C60001000    AB501A0740009000
0000000210000100    198740C785B00900
0000000380000010    5855251673A70090
00000009B0000001    C772BB4A73610009
\end{verbatim}
\end{minipage}
\end{center}
Let the letters \(0,1\) stand for \(XY,XY^2\), respectively, and
multiply in the order written. Let \(S,D,Z\) be the values of the
words \(\mathtt{000011},\mathtt{00111},\mathtt{1100}\), respectively.
Put
\[
 A=XSXS^{-1},\qquad U=A^{26376},\qquad K=ADUD^{-1},\qquad N=U-I.
\]

Here are intermediate checks for the computation. Direct multiplication
gives \(X^2=Y^3=(XY)^7=I\), with \(X,Y,XY\) all nonscalar, and
\(\operatorname{tr}Y=10\), \(\operatorname{tr}(Y^2)=2\).
The determinants are one by perfectness of the triangle group.
Compute \(N\) by repeated squaring. Its first entry is \(N_{11}=7\).
Take \(a\) to be its first column and \(b\) its first row divided by
this entry. Entrywise verification gives
\[
 N=ab,\qquad ba=0,\qquad bK=b.
\]
Starting with \(v=a\) and \(r=b\), iterate \(v\gets Kv\) and
\(r\gets rZ\). Keep fifteen columns beginning with \(a\) and fifteen
rows beginning with \(bZ\). Pairing them gives
\[
 \det\bigl(bZ^iK^ja\bigr)_{\substack{0\le j<15\\1\le i\le15}}
    =3\quad\text{in }\mathbb F_{13},
\]
with \(j\) indexing the rows. Lemma~\ref{lem:cert-eval} gives
\(\langle X,Y\rangle=\mathrm{SL}_{16}(13)\). Since \(X,Y,XY\)
are nonscalar, their prime orders survive in the central quotient.

\subsection{Checking absolute irreducibility on a smaller space}
\label{sec:cert-compress}

When the full matrix algebra is large, one can begin with an operator
of small rank. A frequent choice is \(I+Z+\cdots+Z^6\), where \(Z^7=I\).
In characteristic seven its square is zero, so normalizing it to a
projection by dividing by seven is impossible. The next argument works
even in this case.

\begin{lemma}[Self-adjoint compression]\label{lem:cert-compress}
Let \(V\) be a finite-dimensional vector space over \(F\) with a
nondegenerate symmetric or alternating bilinear form \(B\).
Let \(\mathcal A\subseteq\operatorname{End}_F(V)\) be a unital
\(F\)-algebra closed under adjoints. For a nonzero self-adjoint
\(M\in\mathcal A\), put \(W=MV\). Suppose that
\[
 \begin{aligned}
 \operatorname{span}_F\{aw:a\in\mathcal A,\ w\in W\}&=V,\\
 \{(Ma)|_W:a\in\mathcal A\}&=\operatorname{End}_F(W).
 \end{aligned}
\]
Then \(\mathcal A=\operatorname{End}_F(V)\). For the second condition
it suffices that products of positive length in selected compressions
span \(\operatorname{End}_F(W)\).
\end{lemma}

\begin{proof}
The compressions form a linear space closed under multiplication, since
\((Ma)(Mb)=M(aMb)\). This proves the assertion about products.
For any \(w\in W\) and \(\lambda\in W^*\), choose \(a\in\mathcal A\)
with \((Ma)|_W=w\lambda\). Multiplying on the right by \(M\) gives
\[
 MaM=w(\lambda M)\in\mathcal A.
\]
The functionals \(\lambda M\) are exactly \(B(u,\cdot)\) for \(u\in W\).
Indeed, extend \(\lambda\) to a functional \(B(v,\cdot)\) on \(V\).
Then \(B(v,Mx)=B(Mv,x)\), and \(Mv\) ranges over \(W\) as \(v\)
ranges over \(V\). Left and right multiplication by arbitrary
\(c,d\in\mathcal A\) now give the operators
\[
 cw\,B(d^*u,\cdot).
\]
The two factors can be varied independently. By the first hypothesis
and closure under adjoints the columns span \(V\) and the rows span
\(V^*\). Hence \(\mathcal A\) contains the span of all rank-one
operators, which is \(\operatorname{End}_F(V)\).
\end{proof}

In practice, factor \(M=CL\), with \(C:F^r\to V\) injective and
\(L:V\to F^r\) surjective, where \(r=\operatorname{rank}M\).
The identity \(MaC=C(LaC)\) reduces the second test to matrices
\(LaC\) of size \(r\). For a group preserving \(B\) the adjoint of
each group element is its inverse, giving the required closure of its
action algebra. The full matrix algebra remains full after extending
scalars, which proves absolute irreducibility.

\subsection{Choosing a basis by successive cost levels}
\label{sec:cert-cost}

Compression still leaves a degree estimate to make. One good
specialization proves that a minor is nonzero as a polynomial.
Charging every column of that minor the degree of the longest word
can give a bound larger than the field.

\begin{lemma}[Successive basis extensions]\label{lem:cert-cost}
Suppose a family of vectors spans \(F^n\), where \(n\ge1\).
Assign each vector a nonnegative integer cost. Let \(d_j\) be the
dimension of the span of the vectors of cost at most \(j\) and put
\(d_{-1}=0\). Among finite spanning lists drawn from the family, the
minimum number of entries, minimum maximum cost and minimum total cost
are, respectively,
\[
 n,\qquad \min\{j:d_j=n\},\qquad
 \sum_{j\ge0}(n-d_j)=\sum_{j\ge0}j(d_j-d_{j-1}).
\]
One basis attains all three minima. If the vectors are specializations
at \(t=t_0\) of polynomial columns, with degrees at most \(D_j\) for
columns of cost \(j\), some minor of order \(n\) is nonzero at \(t_0\)
and has degree at most \(\sum_{j\ge0}D_j(d_j-d_{j-1})\).
\end{lemma}

\begin{proof}
Extract a basis from a spanning list. At most \(d_j\) basis vectors
have cost at most \(j\). Summing the numbers of entries of cost greater
than \(j\) over \(j\ge0\) gives the total cost. This proves the lower
bounds. Start at cost zero and extend the basis at each successive level,
adding exactly \(d_j-d_{j-1}\) vectors. This gives equality in all three
bounds as well as both expressions for the total. Return to the original
polynomial columns of this basis. Each term of their determinant uses
one entry from each column, giving the asserted degree bound.
\end{proof}

For example, consider the matrix algebra on a space of dimension 19.
Suppose words at level \(j\) have at most \(j\) factors of degree two,
all other factors being constant, and the cumulative ranks at levels
zero through seven are
\[
 1,\ 2,\ 5,\ 13,\ 34,\ 89,\ 233,\ 361.
\]
The minor then loses rank at no more than
\(\sum_{j=1}^7 2j(d_j-d_{j-1})=4300\) parameters. Using the last level
for every column would give \(14\cdot361=5054\), already exceeding
\(17^3=4913\). The saving also leaves room for a field-of-definition
test, as we shall see next.

\subsection{Avoiding all exceptional conditions at one point}
\label{sec:cert-field}

\begin{lemma}[Inverse images of proper subfields]\label{lem:cert-field}
Let \(V\subseteq\mathbb A^N_{\mathbb F_q}\) be a geometrically irreducible
closed variety of dimension \(s\ge1\) and degree \(\delta\).
Let \(h\in\mathbb F_q[T_1,\ldots,T_N]\) have degree at most \(D\)
and be nonconstant on \(V\). Write \(B_q\) for the union of all proper
subfields of \(\mathbb F_q\). Then
\[
 \#\{v\in V(\mathbb F_q):h(v)\in B_q\}
 \le \delta D\,|B_q|q^{s-1}<2\delta Dq^{s-1/2}.
\]
Let \(g_i\) be finitely many further polynomials, none vanishing
identically on \(V\). If
\[
 |V(\mathbb F_q)|>
   \delta q^{s-1}\Bigl(D|B_q|+\sum_i\deg g_i\Bigr),
\]
there is a single \(v\in V(\mathbb F_q)\) with all \(g_i(v)\ne0\)
and \(\mathbb F_p(h(v))=\mathbb F_q\).
\end{lemma}

\begin{proof}
For each \(a\in B_q\), the hypersurface \(h=a\) does not contain \(V\).
By the affine B\'ezout bound, the geometric irreducible components of the
intersection have total degree at most \(\delta D\) and each has dimension
at most \(s-1\).

An irreducible affine variety over the algebraic closure of dimension
\(r\) and degree \(e\) has at most \(eq^r\) points with coordinates
in \(\mathbb F_q\). To see this, induct on \(r\), the case \(r=0\)
being immediate. For \(r>0\) choose a coordinate nonconstant on the
variety. Its \(q\) possible values on the points under consideration
give hyperplane sections of smaller dimension, each of total degree
at most \(e\). This proves the bound, including for components defined
over larger fields. See also \cite[Theorems~1.1 and 2.1]{LR}.

Sum over \(a\) and use the fact that the degree over \(\mathbb F_p\)
of every proper subfield is a proper divisor of \(f\). Thus
\[
 |B_q|\le\sum_{j=1}^{\lfloor f/2\rfloor}p^j<2\sqrt q.
\]
The same argument bounds the number of points on \(g_i=0\) by
\(\delta(\deg g_i)q^{s-1}\). Adding all these upper bounds proves
the final assertion.
\end{proof}

The exponent in the first estimate is sharp in general. Take
\(V=\mathbb A^s\) and let \(h\) be the first coordinate. For square \(q\)
there are already \(q^{s-1/2}\) points with first coordinate in
\(\mathbb F_{\sqrt q}\). When varying the characteristic one also needs
to check nonconstancy on the component in use. For example, \(2T\)
vanishes identically in characteristic two.

Return to the rank data of Section~\ref{sec:cert-cost}. Over
\(\mathbb F_{17^3}\), suppose in addition that two nonzero polynomials
of degrees at most 228 and 142 must stay nonzero, and that the trace
used to detect the field of definition is \(10t\). The cubic extension
has only one proper subfield. Hence at most \(228+142+17\) additional
points are lost, leaving at least
\[
 4913-4300-228-142-17=226
\]
parameters satisfying all requirements. This calculation illustrates how
the bounds combine. In an application one must still establish the ranks
at the chosen specialization, the formula for the trace and the subgroup
criterion. See \cite{P9}.

\subsection{The last orbit at a fixed product}\label{sec:cert-orbit}

In this subsection \(z\) denotes the product \(xy\) itself.

\begin{lemma}[An orbit-size obstruction]\label{lem:cert-orbit}
Let \(G\) be a finite centreless group, with
\(\operatorname{Inn}(G)\le A\le\operatorname{Aut}(G)\).
Suppose that \(A\) preserves each of the conjugacy classes \(C_2,C_3,C_7\).
Fix \(z\in C_7\) and put
\[
 \Omega_z=\{(x,y)\in C_2\times C_3:xy=z\},\qquad N_z=|\Omega_z|.
\]
If at least \(b_z\) of these pairs generate proper subgroups and
\[
 N_z-b_z<[A:\operatorname{Inn}(G)]\,|C_G(z)|,
\]
no pair in \(C_2\times C_3\) with product in \(C_7\) generates \(G\).
\end{lemma}

\begin{proof}
Since \(A\) acts transitively on \(C_7\), it suffices to fix the product
\(z\). Its stabilizer \(A_z\) acts on \(\Omega_z\). An automorphism
fixing a generating pair fixes \(G\) pointwise. Hence every orbit of
generating pairs in \(\Omega_z\) has size
\[
 |A_z|=\frac{|A|}{|C_7|}
      =[A:\operatorname{Inn}(G)]\,|C_G(z)|.
\]
The hypothesis leaves fewer pairs than this.
\end{proof}

For a set of ordered pairs invariant under simultaneous inner conjugacy
whose products range over \(C_7\), all product fibres have equal size.
Consequently the count at a fixed product is the total count divided by
\(|C_7|\). Equivalently, multiply the total count normalized by \(|G|\)
by the centralizer order \(|C_G(z)|\).

Suppose that each generating orbit must contain 7056 pairs and that the
known proper images leave exactly 7056 pairs unaccounted for. There is
still room for one generating orbit. Finding even one further pair with
the same product \(z\), generating a proper subgroup and absent from
the previous lower bound, rules out this last orbit. This is precisely
the situation for twisted \(E_6\) over the field of two elements in
Section~6 and \cite{P7}.

\section*{Computations and availability}
The tests in Section~\ref{sec:tables} can be used without constructing
matrices or consulting a database. The proofs have different
requirements. In particular, some family theorems depend on computations
with character tables, large determinants, or finite lists of
generators. The descriptions of those checks in this paper identify
the inputs used from the companion manuscripts. The supplementary
scripts for the present paper concern checks on the synthesis and
examples only. They do not reproduce the entire series. Details on
the availability of the computational material are given separately
for each manuscript.

\section*{Use of computational assistance}
OpenAI Codex assisted with mathematical exploration, development
and checking of proofs, programming, computations and preparation
of the English manuscript. The computational checks described here
are internal checks.

\clearpage
\renewcommand{\refname}{Companion manuscripts}

\end{document}